\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother
\newcommand{\papercontents}{{\setcounter{tocdepth}{1}\hypersetup{linkcolor=black}\tableofcontents}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\cO}{\mathcal{O}}
\DeclareMathOperator{\Pic}{Pic}

\usepackage{tikz}
\title[Complex six-spheres of algebraic dimension zero]{Complex six-spheres without nonconstant meromorphic functions or pluricanonical forms}
\author{Ryosuke Adachi}
\email{ryosuke.adc38@gmail.com}
\urladdr{https://orcid.org/0009-0004-2953-4345}
\date{December 27, 2026}
\begin{document}
\begin{abstract}
\leavevmode
Viaclovsky has announced complex structures on the six-sphere of algebraic and Kodaira dimensions zero.
We construct complex threefolds $X$ diffeomorphic to the standard $S^6$ with algebraic dimension $a(X)=0$ and Kodaira dimension $\kappa(X)=-\infty$.
For each $d\in\{6,12\}$, we obtain uncountably many pairwise nonbiholomorphic $X$ whose anticanonical ring $\bigoplus_{m\ge0}H^0(X,K_X^{-m})$ is a polynomial ring $\mathbb C[\varpi]$ with $\deg\varpi=d$.
The divisor of $\varpi$ is a positive multiple $bH$ of a smooth primary Hopf surface $H\subset X$.
To construct $X$, we start from a compact threefold $V$, built from a K3 surface, whose canonical bundle $K_V$ has order $d$, and replace an elliptic curve $E\subset V$ by $H$.
A nowhere vanishing section of $K_V^{d}$ then acquires a pole of order $b$ along $H$.
\end{abstract}
\maketitle
\papercontents

\section{Introduction}\label{sec:introduction}

Which meromorphic functions and pluricanonical forms can a complex structure on the six-sphere carry?
The torus fibrations announced by Claude and Alp\"oge \cite{AC26} and by Viaclovsky \cite{Vi26a} have nonconstant meromorphic functions pulled back from the projective line.
Viaclovsky \cite[Theorem~1.1]{Vi26b} has announced a construction from a K3 surface giving examples with only constant meromorphic functions.
In those examples, some positive power of the canonical bundle still has a nonzero section.
Can all meromorphic functions be constant and all positive plurigenera vanish on the same complex six-sphere?

\subsection{Results}\label{subsec:results}
Write $\mathcal M(X)$ for the field of meromorphic functions of a compact connected complex manifold $X$ and $K_X$ for its canonical bundle.
The algebraic dimension $a(X)$ is the transcendence degree of $\mathcal M(X)$ over $\C$.
The Kodaira dimension $\kappa(X)$ is $-\infty$ precisely when all the positive plurigenera $P_m(X)=\dim H^0(X,K_X^{\otimes m})$ vanish.
A \emph{primary Hopf surface} is the quotient of $\C^2\setminus\{0\}$ by the infinite cyclic group generated by an automorphism of $\C^2$ that fixes the origin and contracts $\C^2$ to it.

\begin{theorem}\label{thm:sphere}
For each $d\in\{6,12\}$, there are uncountably many pairwise nonbiholomorphic compact complex threefolds $X$ diffeomorphic to the standard smooth $S^6$ with
\[
  \mathcal M(X)=\C,\qquad P_m(X)=0\quad(m\ge1).
\]
Thus $(a(X),\kappa(X))=(0,-\infty)$.
The graded anticanonical ring
\[
  \bigoplus_{m\ge0}H^0(X,K_X^{\otimes(-m)})
\]
is a polynomial algebra over $\C$ on one generator of degree $d$.
There are a smooth primary Hopf surface $H\subset X$ and an integer $b$ with $0<b<d$ and $\gcd(b,d)=1$ such that the generator has divisor $bH$.
\end{theorem}

We first construct a threefold $V$ with $\mathcal M(V)=\C$ on which $K_V$ has order $d$, and then replace an elliptic curve $E\subset V$ by $H$.
This gives an identification
\[
  p_X\colon X\setminus H\xrightarrow{\ \sim\ } V\setminus E .
\]
Since $E$ has codimension two, meromorphic functions and pluricanonical forms on $V\setminus E$ extend to $V$.
Hence $\mathcal M(X)=\C$, and every pluricanonical form on $X$ comes from a constant multiple of a power of a frame $\Omega$ of $K_V^{\otimes d}$.
The replacement is chosen so that $\Omega$ acquires a pole of order $b$ along $H$.
Thus $X$ has no nonzero pluricanonical forms, while $\Omega^{-1}$ extends across $H$ and generates the anticanonical ring.

The order of the pole is $b=d(1-\beta_1-\beta_2)$ for two weights $\beta_1,\beta_2\in(0,1)$, defined in \eqref{eq:weights} by the periods of $E$ and the return map transverse to $E$.
Replacing the return map by its inverse if necessary, we obtain $\beta_1+\beta_2<1$.
For such small weights, a first-order approximation to the neighborhood of $E$ may not suffice, so we use a holomorphic model that agrees with the neighborhood to high finite order.

The divisor of the generator determines $H$.
As a gluing parameter varies, the Jacobian determinant at zero of the contraction defining $H$ distinguishes uncountably many of the resulting complex structures.

\subsection{Relation to earlier work}\label{subsec:earlier}
We use an existing K3 automorphism and modify the analytic replacement to produce a pole.

\emph{Algebraic and Kodaira dimensions.}
\Cref{tab:map} places \cref{thm:sphere} among the possible pairs $(a(X),\kappa(X))$ for complex structures $X$ on the standard smooth $S^6$.
Ratios of pluricanonical forms of the same degree are meromorphic functions, so $\kappa(X)\le a(X)$.
In companion papers, we prove that $a(X)\le1$ \cite[Theorem~1.1]{B1} and exclude the pair $(1,0)$ \cite[Theorem~1.1]{B2}.
The table lists examples from \cite{B2} and examples announced by Viaclovsky \cite{Vi26b} and by Katzarkov, Lee, Lupercio, Meersseman and Verjovsky \cite{KLLMV26}.
Assuming these announced theorems, whose proofs we have not verified, \cref{thm:sphere} and the companion papers show that exactly the remaining four pairs occur.
The proof of \cref{thm:sphere} uses neither the results of \cite{B1,B2} nor the announced examples.

\begin{table}[ht]
\centering
\caption{Algebraic and Kodaira dimensions of complex structures on $S^6$. A reference in a cell without further comment gives examples. The examples for $(0,0)$ and $(1,1)$ are announced in the cited preprints and are not verified here.}\label{tab:map}
\begin{tabular}{@{}llll@{}}
\toprule
 & $\kappa=-\infty$ & $\kappa=0$ & $\kappa=1$\\
\midrule
$a=0$ & \cref{thm:sphere} & \cite[Theorem~1.1]{Vi26b} & excluded by $\kappa\le a$\\
$a=1$ & \cite[Theorem~1.2]{B2} & excluded by \cite[Theorem~1.1]{B2} & \cite[Theorem~14]{KLLMV26}\\
\bottomrule
\end{tabular}
\end{table}

\emph{The K3 surface.}
We use McMullen's projective K3 surface and automorphism \cite[Theorem~8.1]{McM}.
The gluing, the use of a curve in the fixed locus of an action to control meromorphic functions and the relative homology argument follow Viaclovsky \cite[Sections~2, 3, 5--7]{Vi26b}.
We give these arguments here for the powers and signs of the automorphism that we need.
A comparison of local intersection multiplicities supplies a nondegenerate periodic point for each of the two degrees.

\emph{The replacement.}
Tsuji \cite[(1.11)--(1.12)]{Ts84} replaces an elliptic curve in a linear model by a Hopf surface.
Viaclovsky \cite[Section~4 and Appendix~A]{Vi26b} uses a smooth comparison and extends the complex structure, with large weights in the estimates.
Viaclovsky's replacement preserves the plurigenera \cite[Proposition~4.4]{Vi26b}.
The replacement theorem (\cref{thm:replacement}) assumes a suspension presentation along the curve and allows both weights to lie strictly between zero and one.
In our examples, the replacement eliminates all nonzero sections of positive powers of the canonical bundle.
We use neither a holomorphic linearization of the suspension nor an assumption that the transverse map embeds in a holomorphic flow.

\subsection{Outline}\label{subsec:outline}
\Cref{sec:replacement} states the replacement theorem and explains how to choose the weights.
\Cref{sec:jets,sec:periods,sec:extension} prove it.
\Cref{sec:automorphism} supplies the K3 data, and \cref{sec:gluing} constructs $V$ and computes its functions and forms.
A meridian of $H$ represents a generator of $\pi_1(V)$ under the identification of complements, as shown in \cref{fig:meridian}.
\Cref{sec:sphere} uses this to prove simple connectivity, computes integral homology and completes the proof of \cref{thm:sphere}.

\subsection{Notation}\label{subsec:notation}
All threefolds and surfaces are compact connected complex manifolds unless an open set is specified.
We use tensor powers with negative exponent for powers of the dual.
For nonnegative functions, $u_1\asymp u_2$ means two-sided bounds by positive constant multiples.

\subsection{AI disclosure}\label{subsec:ai}
The proofs of the main results were found with GPT-6.3 Astra.
The text, the comparison with the literature and the review of the manuscript were produced with GPT-6.3 Astra, Claude Fable~5.2 and Claude Opus~5.6.
The author directed the research, chose the problem and the standards for publication, and edited the manuscript.
The author is responsible for the submission.
\section{Replacing an elliptic curve by a Hopf surface}\label{sec:replacement}

The replacement theorem relates a small transverse circle about the Hopf surface to a cycle on the elliptic curve.

\subsection{The suspension}\label{subsec:suspension}
We describe the neighborhood of the elliptic curve required for the replacement.
Put $c=2\pi i$ and fix $L\in\C$ with $\Re L<0$.
Consider an elliptic curve $E=\C/(c\Z+L\Z)$ embedded in a compact connected complex threefold $V$.
A \emph{meridian} of a smooth divisor is a small circle about it in a transverse complex disk.
In the new coordinates, translation by $c$ induces the map defining the Hopf quotient.

\begin{definition}\label{def:presentation}
A \emph{suspension presentation} along $E$ consists of a biholomorphic germ $f$ of $(\C^2,0)$, a holomorphic germ $h\colon(\C^2,0)\to(\C,0)$ and a holomorphic local isomorphism $\pi$ into $V$ along $\{0\}\times\C$ with the following properties.
On the line $z=0$, the map $\pi(z,w)$ is the given covering of $E$.
As germs along that line, $\pi B=\pi D=\pi$ for
\begin{equation}\label{eq:suspension}
  B(z,w)=(z,w+c),\qquad D(z,w)=(f(z),w+L+h(z)).
\end{equation}
Over each bounded interval of values of $\Re w/\Re L$, we require that $\pi$ and $D$ are defined and that these identities hold on a tube $\|z\|<\varrho$.
Here, $\varrho>0$ may depend on the interval but not on $\Im w$.
\end{definition}

Let $\lambda_1,\lambda_2$ be the eigenvalues of $df_0$.
Choose $\alpha_j$ with $e^{c\alpha_j}=\lambda_j$, taking equal values for equal eigenvalues, and put
\begin{equation}\label{eq:weights}
  \ell=c^2/L,\qquad \rho=e^\ell,\qquad
  \beta_j=\frac{\Re(\ell\alpha_j)}{\Re\ell}.
\end{equation}
Here, $\Re\ell>0$.

\begin{theorem}\label{thm:replacement}
Suppose $E\subset V$ has a suspension presentation as in \cref{def:presentation}, with $0<\beta_j<1$ for both weights in \eqref{eq:weights}.
There are a compact connected complex threefold $X$, a smooth divisor $H\subset X$ and a biholomorphism $p_X\colon X\setminus H\to V\setminus E$ with the following properties.
\begin{enumerate}
\item\label{it:hopf} The divisor $H$ is the primary Hopf surface $(\C^2\setminus\{0\})/\langle\Gamma\rangle$ for a polynomial automorphism $\Gamma$ contracting to zero.
Its eigenvalues at zero are $e^{-\ell\alpha_j}$, and its complex Jacobian determinant is the constant $e^{-\ell(\alpha_1+\alpha_2)}$.
The normal bundle of $H$ is the quotient of $(\C^2\setminus\{0\})\times\C$ by $(s,v)\mapsto(\Gamma(s),\rho v)$.
\item\label{it:meridian} The image under $p_X$ of a meridian of $H$ is freely homotopic in $V$, up to orientation, to the $L$-cycle on $E$.
\item\label{it:jacobian} For any smooth Hermitian metrics and any reduced local holomorphic equation $a=0$ for $H$, one has locally
\begin{equation}\label{eq:jacobian}
  |\det_{\C}dp_X|\asymp |a|^{\beta_1+\beta_2-1}.
\end{equation}
\end{enumerate}
\end{theorem}

As \cref{fig:replacement} shows, a submanifold of codimension two is replaced by one of codimension one, along which forms can have poles.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \begin{scope}
  \draw[rounded corners=14pt] (-2.6,-1.45) rectangle (2.6,1.45);
  \node[anchor=north west] at (-2.5,1.4) {$V$};
  \fill[black!12,even odd rule] (0,0) ellipse (1.75 and .98) (0,0) ellipse (.95 and .3);
  \draw[densely dashed] (0,0) ellipse (1.75 and .98);
  \draw[densely dashed] (0,0) ellipse (.95 and .3);
  \draw[thick] (0,0) ellipse (1.35 and .64);
  \node at (0,0) {$E$};
  \node at (0,-1.8) {$E$ has codimension two};
 \end{scope}
 \draw[->] (4.35,0)--(3,0) node[midway,above] {$p_X$};
 \begin{scope}[shift={(7.35,0)}]
  \draw[rounded corners=14pt] (-2.6,-1.45) rectangle (2.6,1.45);
  \node[anchor=north west] at (-2.5,1.4) {$X$};
  \fill[black!12,even odd rule] (0,0) ellipse (1.75 and .98) (0,0) ellipse (.95 and .3);
  \draw[densely dashed] (0,0) ellipse (1.75 and .98);
  \draw[densely dashed] (0,0) ellipse (.95 and .3);
  \fill[black!45,even odd rule] (0,0) ellipse (1.48 and .76) (0,0) ellipse (1.22 and .52);
  \draw (0,0) ellipse (1.48 and .76);
  \draw (0,0) ellipse (1.22 and .52);
  \node at (0,0) {$H$};
  \node at (0,-1.8) {$H$ has codimension one};
 \end{scope}
\end{tikzpicture}
\caption{The replacement of $E$ by $H$, shown schematically. The shaded regions are neighborhoods of $E$ and $H$. The map $p_X$ identifies the complements $X\setminus H$ and $V\setminus E$.}\label{fig:replacement}
\end{figure}

\subsection{Choosing the sign}\label{subsec:sign}
A nonreal period $L$ allows us to adjust the weights even when the gluing parameter $e^L$ is real.
Before constructing $V$, we can replace the transverse germ $f$ by its inverse.

\begin{lemma}\label{lem:sign}
Let $f$ be a biholomorphic germ of $(\C^2,0)$ and let $c=2\pi i$.
Suppose neither eigenvalue of $df_0$ is one and their product is a root of unity of order $d>1$.
For one of $f$ and $f^{-1}$, there are fixed choices of $\alpha_1,\alpha_2$ as in \eqref{eq:weights} such that, for all sufficiently large real $T$ and $L=-T+c$,
\[
  0<\beta_j<1,\qquad 0<A:=\alpha_1+\alpha_2=\beta_1+\beta_2<1.
\]
Then $b=d(1-A)$ is an integer coprime to $d$.
\end{lemma}

\begin{proof}
For $L=-T+c$, we have $\ell=4\pi^2(T+2\pi i)/(T^2+4\pi^2)$.
The term involving the imaginary part in
\[
  \beta_j=\Re\alpha_j-\frac{2\pi}{T}\Im\alpha_j
\]
moves an integral real part off the endpoint.
For $\lambda_j$ off the positive real axis, take $0<\Re\alpha_j<1$.
For positive $\lambda_j\ne1$, we have $\Im\alpha_j\ne0$.
Take $\Re\alpha_j=0$ if $\Im\alpha_j<0$ and $\Re\alpha_j=1$ if $\Im\alpha_j>0$.
Thus $0<\beta_j<1$ for large $T$.

Since $e^{cA}=\lambda_1\lambda_2$ is a root of unity of order $d$, $A$ is real and rational with exact denominator $d$.
In particular, $\beta_1+\beta_2=A$.
Hence $A\in(0,2)\setminus\{1\}$.
If $A>1$, the inverse germ with logarithms $1-\alpha_j$ has weights $1-\beta_j$ and sum $2-A$.
In either case, the exact denominator $d$ gives $b\in\Z$ and $\gcd(b,d)=1$.
\end{proof}
\section{A holomorphic model of prescribed order}\label{sec:jets}
A finite jet of the suspension has a holomorphic flow model, even when the original germ has no holomorphic linearization.
We retain the translation term along the curve in the jet.

Put $\delta=\frac12\min_j\beta_j$ and choose an integer $N$ with $\delta(N-2)>12$.
Put also
\[
 \kappa_0=\frac{|\ell|}{2\pi\Re\ell},\qquad \eta=\frac{\delta}{6\kappa_0}.
\]
In a Jordan basis, let $\mathsf A=\operatorname{diag}(\lambda_j)$ leave $w$ unchanged.

\begin{lemma}\label{lem:jet}
In the setting of \cref{thm:replacement}, fix $N$ and $\mathsf A$ as in this section.
After a holomorphic change of coordinates commuting with $B$ and fixing the lifted curve, there are polynomials $P,Q$ in $z$ that vanish at zero.
They satisfy $P(\mathsf A z)=\mathsf A P(z)$ and $Q(\mathsf A z)=Q(z)$, and $dP_0$ is nilpotent.
Let $\Phi^\tau(z,w)=(Z^\tau(z),w+U^\tau(z))$ be the local flow of $(P,L+Q)$.
Then $D_0=\mathsf A\Phi^1$ satisfies $D-D_0=O(\|z\|^{N+1})$.
\end{lemma}

\begin{proof}
We first remove nonresonant terms degree by degree and then take the logarithm of the resulting finite jet.
This is the finite-order counterpart of the formal decomposition and logarithm in Rib\'on \cite[Proposition~2.1 and Lemma~2.2]{Ri12}.

\emph{Notation.}
Let $z=(z_1,z_2)$ be linear coordinates in which $df_0$ has Jordan form, and let $e_1,e_2$ be the corresponding basis.
Then $df_0=\mathsf A\mathsf N$ with $\mathsf N=\mathsf A^{-1}df_0$ unipotent and $\mathsf A\mathsf N=\mathsf N\mathsf A$.
For a multi-index $I=(i_1,i_2)$, write $z^I=z_1^{i_1}z_2^{i_2}$, $|I|=i_1+i_2$ and $\lambda^I=\lambda_1^{i_1}\lambda_2^{i_2}$.
A monomial map $z^Ie_j$ is \emph{resonant} if $\lambda^I=\lambda_j$, and a monomial function $z^I$ is \emph{invariant} if $\lambda^I=1$.
A polynomial map $R$ is a sum of resonant monomials exactly when $R(\mathsf Az)=\mathsf AR(z)$.
A polynomial function is a sum of invariant monomials exactly when it is unchanged by $z\mapsto\mathsf Az$.

\emph{Step 1: the transverse germ.}
Let $k\ge2$ and suppose that all terms of $f$ of degree less than $k$ are resonant.
This holds for $k=2$ because $df_0$ commutes with $\mathsf A$.
Let $R$ be a homogeneous polynomial map of degree $k$ and put $\tilde f=(\mathrm{id}+R)\circ f\circ(\mathrm{id}+R)^{-1}$.
Since $(\mathrm{id}+R)^{-1}(z)=z-R(z)+O(\|z\|^{k+1})$, we get
\[
 \tilde f(z)=f(z)+R(df_0z)-df_0R(z)+O(\|z\|^{k+1}).
\]
Thus $\tilde f$ and $f$ have the same terms of degree less than $k$, and the terms of degree $k$ differ by $\mathcal S_1R-\mathcal S_2R$ with $\mathcal S_1R=R\circ df_0$ and $\mathcal S_2R=df_0\circ R$.
For complex numbers $\mu,\nu$, let $\mathcal V_k^{\mu,\nu}$ be the span of the monomial maps $z^Ie_j$ with $|I|=k$, $\lambda^I=\mu$ and $\lambda_j=\nu$.
These spaces decompose the space of homogeneous maps of degree $k$, and $R\in\mathcal V_k^{\mu,\nu}$ exactly when $R\circ\mathsf A=\mu R$ and $\mathsf A\circ R=\nu R$.
Since $\mathsf N$ commutes with $\mathsf A$, the commuting operators $R\mapsto R\circ\mathsf N$ and $R\mapsto\mathsf N\circ R$ preserve each $\mathcal V_k^{\mu,\nu}$.
Both are unipotent, because $\mathsf N$ and its symmetric powers are unipotent.
On $\mathcal V_k^{\mu,\nu}$, the operator $\mathcal S_1$ is therefore $\mu$ times a unipotent operator and $\mathcal S_2$ is $\nu$ times a commuting unipotent operator.
Hence $\mathcal S_1-\mathcal S_2$ equals $\mu-\nu$ plus a nilpotent operator on $\mathcal V_k^{\mu,\nu}$, and it is invertible there when $\mu\ne\nu$.
Choose $R$ in the sum of the spaces $\mathcal V_k^{\mu,\nu}$ with $\mu\ne\nu$ so that $\mathcal S_1R-\mathcal S_2R$ cancels the nonresonant terms of degree $k$ of $f$.
After the change $z\mapsto z+R(z)$, all terms of $f$ of degree at most $k$ are resonant.
Induction on $k$ up to $N$ makes all terms of $f$ of degree at most $N$ resonant and leaves $df_0$ unchanged.

\emph{Step 2: the translation term.}
Let $k\ge1$ and suppose that all terms of $h$ of degree less than $k$ are invariant.
For a homogeneous polynomial function $\varphi$ of degree $k$, the change $w\mapsto w+\varphi(z)$ leaves $f$ unchanged and replaces $h$ by $h+\varphi\circ f-\varphi$.
The terms of degree less than $k$ are unchanged, and the terms of degree $k$ change by $\varphi\circ df_0-\varphi$.
On the span of the monomials $z^I$ with $|I|=k$ and $\lambda^I=\mu$, the operator $\varphi\mapsto\varphi\circ df_0$ is $\mu$ times a unipotent operator, as in Step~1.
Hence $\varphi\mapsto\varphi\circ df_0-\varphi$ is invertible there when $\mu\ne1$, and a suitable $\varphi$ cancels the terms of degree $k$ of $h$ that are not invariant.
Induction on $k$ up to $N$ makes all terms of $h$ of degree at most $N$ invariant.
The composite change of coordinates has the form $(z,w)\mapsto(z+R_*(z),w+\varphi_*(z))$ with polynomials $R_*,\varphi_*$ vanishing at zero.
It is a biholomorphic germ along $z=0$, commutes with $B$ and fixes the points with $z=0$.
In the new coordinates, the presentation still satisfies \cref{def:presentation}, with possibly smaller tube radii.

\emph{Step 3: the logarithm.}
Let $\mathfrak m=(z_1,z_2)$ in $\C[z_1,z_2]$ and let $\mathcal O_N=\C[z_1,z_2]/\mathfrak m^{N+1}$.
Let $g_0$ and $h_0$ be the sums of the terms of degree at most $N$ of $\mathsf A^{-1}f$ and of $h$.
By Steps~1 and~2, $g_0(\mathsf Az)=\mathsf Ag_0(z)$ and $h_0(\mathsf Az)=h_0(z)$, and $d(g_0)_0=\mathsf N$.
On the finite-dimensional space $\mathcal O_N\oplus\C w$, define a linear operator $\mathcal S$ by
\[
 \mathcal S(a)=a\circ g_0\bmod\mathfrak m^{N+1}\quad(a\in\mathcal O_N),\qquad \mathcal S(w)=w+h_0 .
\]
It is well defined because $g_0(0)=0$.
The restriction of $\mathcal S$ to $\mathcal O_N$ is an algebra endomorphism that preserves the powers of $\mathfrak m$.
On $\mathfrak m^k/\mathfrak m^{k+1}$, it is the $k$th symmetric power of the transpose of $\mathsf N$, which is unipotent.
Since $\mathcal S(w)-w=h_0$ lies in $\mathfrak m$, the operator $\mathcal R=\mathcal S-1$ is nilpotent.
Put $\mathcal X=\log\mathcal S=\sum_{j\ge1}(-1)^{j+1}\mathcal R^j/j$, a finite sum with $\mathcal S=\exp\mathcal X$.
The logarithm of a unipotent algebra automorphism is a derivation.
Indeed, for the multiplication $\mathsf m$ of $\mathcal O_N$, we have $\mathsf m(\mathcal S\otimes\mathcal S)=\mathcal S\mathsf m$, and taking logarithms gives $\mathsf m(\mathcal X\otimes1+1\otimes\mathcal X)=\mathcal X\mathsf m$.
Let $\mathsf A^*$ be the operator with $\mathsf A^*(a)=a\circ\mathsf A$ for $a\in\mathcal O_N$ and $\mathsf A^*(w)=w$.
It commutes with $\mathcal S$ by the equivariance of $g_0$ and $h_0$, hence with $\mathcal X$.
Since $\mathcal R$ maps $\mathfrak m$ and $w$ into $\mathfrak m$, so does $\mathcal X$.
Let $P_j$ and $Q$ be the polynomials of degree at most $N$ that represent $\mathcal X(z_j)$ and $\mathcal X(w)$, and put $P=(P_1,P_2)$.
They vanish at zero.
A derivation is determined by its values on the generators, so $\mathcal X(a)=\sum_jP_j\partial_ja\bmod\mathfrak m^{N+1}$ for $a\in\mathcal O_N$.
The commutation with $\mathsf A^*$ gives $P_j\circ\mathsf A=\lambda_jP_j$ and $Q\circ\mathsf A=Q$ modulo $\mathfrak m^{N+1}$.
Both sides have degree at most $N$, so $P(\mathsf Az)=\mathsf AP(z)$ and $Q(\mathsf Az)=Q(z)$ as polynomials.
On $\mathfrak m/\mathfrak m^2$, the operator $\mathcal X$ is the logarithm of the transpose of $\mathsf N$.
Hence $dP_0$ is the logarithm of $\mathsf N$, which is nilpotent.

Let $(Z^\tau(z),w+U_0^\tau(z))$ be the flow of the polynomial vector field $(P,Q)$ for $0\le\tau\le1$.
It is holomorphic in a neighborhood of $z=0$, and $Z^\tau(0)=0$ and $U_0^\tau(0)=0$ because the field vanishes at $z=0$.
Define operators $\mathcal S_1^\tau$ on $\mathcal O_N\oplus\C w$ by $\mathcal S_1^\tau(a)=a\circ Z^\tau\bmod\mathfrak m^{N+1}$ and $\mathcal S_1^\tau(w)=w+U_0^\tau\bmod\mathfrak m^{N+1}$.
The flow equation gives $\frac{d}{d\tau}(a\circ Z^\tau)=(\sum_jP_j\partial_ja)\circ Z^\tau$ and $\frac{d}{d\tau}U_0^\tau=Q\circ Z^\tau$.
Hence $\frac{d}{d\tau}\mathcal S_1^\tau=\mathcal S_1^\tau\mathcal X$ and $\mathcal S_1^0=1$.
This linear equation has the unique solution $\exp(\tau\mathcal X)$, so $\mathcal S_1^1=\mathcal S$.
Applied to $z_j$ and to $w$, this says
\[
 Z^1=\mathsf A^{-1}f+O(\|z\|^{N+1}),\qquad U_0^1=h+O(\|z\|^{N+1}).
\]
The field $L\partial_w$ commutes with $(P,Q)$.
Hence the flow of $(P,L+Q)$ is $\Phi^\tau(z,w)=(Z^\tau(z),w+U^\tau(z))$ with $U^\tau=L\tau+U_0^\tau$.
For $D_0=\mathsf A\Phi^1$, we obtain $D_0(z,w)=(\mathsf AZ^1(z),w+L+U_0^1(z))$, which agrees with $D$ in \eqref{eq:suspension} up to $O(\|z\|^{N+1})$.
\end{proof}

From here on, we use the coordinates of \cref{lem:jet}.
The flow is needed for complex times of size comparable to $|\log|t||$, on a domain that we now fix.

\begin{lemma}\label{lem:flow}
Let $P,Q$ be as in \cref{lem:jet} and let $\eta$ be as above.
There are a norm $\|\cdot\|$ on $\C^2$ and constants $\varrho_0>0$ and $C_Q>0$ with the following properties.
Put
\[
 \mathcal W=\{(\tau,z)\in\C\times\C^2:\ e^{\eta|\tau|}\|z\|<\varrho_0\}.
\]
\begin{enumerate}
\item\label{it:flow-exists} There are holomorphic maps $(\tau,z)\mapsto Z^\tau(z)$ and $(\tau,z)\mapsto U^\tau(z)$ on $\mathcal W$ such that $\Phi^\tau(z,w)=(Z^\tau(z),w+U^\tau(z))$ satisfies $\Phi^0=\mathrm{id}$ and $\frac{\partial}{\partial\tau}\Phi^\tau=(P,L+Q)\circ\Phi^\tau$.
\item\label{it:flow-estimate} On $\mathcal W$,
\begin{equation}\label{eq:flow-estimate}
 \|Z^\tau(z)\|\le e^{\eta|\tau|}\|z\|,\qquad
 |U^\tau(z)-L\tau|\le C_Q|\tau|e^{\eta|\tau|}\|z\| .
\end{equation}
\item\label{it:flow-group} If $e^{\eta(|\tau_1|+|\tau_2|)}\|z\|<\varrho_0$, then $\Phi^{\tau_1}(\Phi^{\tau_2}(z,w))=\Phi^{\tau_1+\tau_2}(z,w)$.
\item\label{it:flow-equivariant} If $(\tau,z)$ and $(\tau,\mathsf Az)$ lie in $\mathcal W$, then $Z^\tau(\mathsf Az)=\mathsf AZ^\tau(z)$ and $U^\tau(\mathsf Az)=U^\tau(z)$.
\item\label{it:flow-linear} For all $\tau$, we have $Z^\tau(0)=0$, $U^\tau(0)=L\tau$ and $d(Z^\tau)_0=\exp(\tau\,dP_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $dP_0$ is nilpotent, it is strictly upper triangular in a suitable basis.
Rescaling the basis vectors gives a norm whose operator norm satisfies $\|dP_0\|\le\eta/2$.
Since $P(z)=dP_0z+O(\|z\|^2)$ and $Q(0)=0$, there are $\varrho_0>0$ and $C_Q$ with $\|P(z)\|\le\eta\|z\|$ and $|Q(z)|\le C_Q\|z\|$ for $\|z\|<\varrho_0$.

\ref{it:flow-exists} and \ref{it:flow-estimate}
Fix $(\tau,z)\in\mathcal W$ and let $\zeta$ be the maximal solution of $\zeta'(\sigma)=\tau P(\zeta(\sigma))$ with $\zeta(0)=z$, for real $\sigma\ge0$.
As long as $\|\zeta\|<\varrho_0$, we have $\|\zeta(\sigma)\|\le\|z\|+\int_0^\sigma|\tau|\eta\|\zeta\|$, and Gr\"onwall's inequality gives $\|\zeta(\sigma)\|\le e^{\eta|\tau|\sigma}\|z\|$.
For $\sigma\le1$, the right-hand side is less than $\varrho_0$.
Hence the solution cannot reach the sphere of radius $\varrho_0$ before $\sigma=1$, and it exists on $[0,1]$ with this bound.
Put $Z^\tau(z)=\zeta(1)$.
The equation depends holomorphically on $\tau$ and on the initial value, so $Z$ is holomorphic on $\mathcal W$.
Rescaling $\sigma$ shows that $\zeta(\sigma)=Z^{\sigma\tau}(z)$.
Hence $\frac{d}{d\sigma}Z^{\sigma\tau}(z)=\tau P(Z^{\sigma\tau}(z))$.
Since $Z^\tau(z)$ is holomorphic in $\tau$, the left-hand side at $\sigma=1$ is $\tau\frac{\partial}{\partial\tau}Z^\tau(z)$.
Thus $\frac{\partial}{\partial\tau}Z^\tau=P\circ Z^\tau$ for $\tau\ne0$, and for $\tau=0$ by continuity.
For fixed $z$, the set of $\tau$ with $(\tau,z)\in\mathcal W$ is a disk about zero.
Define $U^\tau(z)=L\tau+\int_0^\tau Q(Z^{\tau'}(z))\,d\tau'$ along the segment from $0$ to $\tau$.
Then $U$ is holomorphic with $\frac{\partial}{\partial\tau}U^\tau=L+Q\circ Z^\tau$, and the bound on $Q$ gives the second estimate in \eqref{eq:flow-estimate}.

\ref{it:flow-group}
Fix $z$ and $\tau_2$.
The condition holds for $\tau_1$ in a disk about zero.
On this disk, both sides are defined by \ref{it:flow-estimate}, are holomorphic in $\tau_1$, solve $y'=(P,L+Q)(y)$ and agree at $\tau_1=0$.
Along each ray from zero, this is an ordinary differential equation with a polynomial right-hand side, so the two solutions agree.

\ref{it:flow-equivariant}
Both $\tau'\mapsto\Phi^{\tau'}(\mathsf Az,w)$ and $\tau'\mapsto\mathsf A\Phi^{\tau'}(z,w)$ are defined on the segment from $0$ to $\tau$.
Both solve $y'=(P,L+Q)(y)$, because $P(\mathsf Az)=\mathsf AP(z)$ and $Q(\mathsf Az)=Q(z)$, and they agree at $\tau'=0$.

\ref{it:flow-linear}
The constant curve $(0,w+L\tau)$ solves the flow equation because $P(0)=0$ and $Q(0)=0$.
Differentiating the equation for $Z^\tau$ at $z=0$ gives $\frac{\partial}{\partial\tau}d(Z^\tau)_0=dP_0\,d(Z^\tau)_0$.
\end{proof}

Following Viaclovsky \cite[Section~4.1 and Appendix~A]{Vi26b}, we construct a smooth comparison of the original presentation with the model.
Write $\upsilon=\Re w/\Re L$.
For an interval $I\subset\R$ and $\varrho>0$, the \emph{tube} over $I$ of radius $\varrho$ is
\[
 \mathcal T(I,\varrho)=\{(z,w)\in\C^2\times\C:\ \|z\|<\varrho,\ \upsilon\in I\}.
\]
The map $B$ preserves $\upsilon$ and every tube.
By \cref{lem:flow}, the map $D_0=\mathsf A\Phi^1$ is defined for $\|z\|<\varrho_0e^{-\eta}$, commutes with $B$, and has the form
\begin{equation}\label{eq:model-deck}
 D_0(z,w)=(\mathsf AZ^1(z),w+U^1(z)),\qquad U^1(z)=L+O(\|z\|).
\end{equation}
Its inverse is $\Phi^{-1}\mathsf A^{-1}$.
For each integer $k$, the power $D_0^k$ is therefore a biholomorphic map between neighborhoods of $z=0$ that preserves $z=0$ and satisfies
\begin{equation}\label{eq:model-height}
 \upsilon\circ D_0^k=\upsilon+k+O(\|z\|),\qquad \|z\circ D_0^k\|\asymp\|z\|,
\end{equation}
with constants depending on $k$.
Let $J_V$ be the complex structure on $V$ and $J_{\rm st}$ the standard structure on $\C^2\times\C$.

\begin{lemma}\label{lem:comparison}
For every integer $m\ge1$, put $I_m=(-m,m)$.
There are $\varrho_m>0$, a constant $C_m$ and a smooth map $\theta\colon\mathcal T(I_m,\varrho_m)\to V$ with the following properties.
The maps for different $m$ agree on the intersections of their domains.
\begin{enumerate}
\item\label{it:theta-invariant} We have $\theta B=\theta$, and $\theta(D_0x)=\theta(x)$ whenever $x$ and $D_0x$ lie in $\mathcal T(I_m,\varrho_m)$.
\item\label{it:theta-diffeo} The map $\theta$ is a local diffeomorphism, and $\theta(0,w)=\pi(0,w)$.
\item\label{it:theta-structure} The real derivatives satisfy
\begin{equation}\label{eq:comparison}
 \bigl|D_{\mathbb R}^j(\theta^*J_V-J_{\rm st})\bigr|\le C_m\|z\|^{N-j},\qquad 0\le j\le2.
\end{equation}
\item\label{it:theta-lifts} If $\theta(x)=\theta(x')$, then $x'=D_0^kB^qx$ for integers $k,q$ with $|k|\le2m$.
\item\label{it:theta-curve} If $\theta(x)\in E$, then $z(x)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The strip.}
The map $DD_0^{-1}$ is a biholomorphic germ along $z=0$.
By \eqref{eq:suspension} and \eqref{eq:model-deck}, the difference $\mathsf r=DD_0^{-1}-\mathrm{id}$ depends only on $z$.
By \cref{lem:jet}, $\mathsf r(z)=O(\|z\|^{N+1})$.
Fix $\epsilon=1/8$ and a smooth function $\chi\colon\R\to[0,1]$ with $\chi=0$ on $(-\infty,1/4]$ and $\chi=1$ on $[3/4,\infty)$.
Let $\mathcal T_0=\mathcal T((-\epsilon,1+\epsilon),\varrho')$ and define
\[
 \Theta_0=\mathrm{id}+\chi(\upsilon)\,\mathsf r(z),\qquad \theta_0=\pi\circ\Theta_0\quad\text{on }\mathcal T_0 .
\]
We take $\varrho'$ so small that $\mathsf r$ is defined for $\|z\|<\varrho'$ and that $\Theta_0(\mathcal T_0)$ and $D_0^{-1}(\mathcal T_0)$ lie in the tube over $(-2,2)$ on which \cref{def:presentation} gives $\pi$, $D$ and $\pi D=\pi$.
Where $\upsilon\le1/4$, we have $\theta_0=\pi$.
Where $\upsilon\ge3/4$, we have $\Theta_0=DD_0^{-1}$ and $\theta_0=\pi DD_0^{-1}$.
Since $\mathsf r$ depends only on $z$ and $\upsilon B=\upsilon$, the map $\Theta_0$ commutes with $B$, and $\theta_0B=\theta_0$.

\emph{Definition of $\theta$.}
Fix $m$.
By \eqref{eq:model-height}, we can choose $\varrho_m$ so small that, for all $|k|\le m+2$, the power $D_0^{-k}$ is defined on $\mathcal T(I_m,\varrho_m)$ and satisfies
\begin{equation}\label{eq:height-shift}
 |\upsilon\circ D_0^{-k}-\upsilon+k|<\epsilon/2,\qquad \|z\circ D_0^{-k}\|<\varrho' .
\end{equation}
For $x\in\mathcal T(I_m,\varrho_m)$, let $K(x)$ be the set of integers $k$ with $|k|\le m+2$ and $D_0^{-k}x\in\mathcal T_0$.
It contains the integer part of $\upsilon(x)$ by \eqref{eq:height-shift}.
Again by \eqref{eq:height-shift}, every $k\in K(x)$ lies between $\upsilon(x)-1-3\epsilon/2$ and $\upsilon(x)+3\epsilon/2$, so $|k|\le m+1$.
Define
\[
 \theta(x)=\theta_0(D_0^{-k}x),\qquad k\in K(x).
\]
To see that this does not depend on $k$, let $k<k'$ be in $K(x)$ and put $y=D_0^{-k'}x$ and $y'=D_0^{-k}x=D_0^{k'-k}y$.
The bounds on the elements of $K(x)$ give $k'=k+1$.
By \eqref{eq:height-shift}, $\upsilon(x)-k<\upsilon(y')+\epsilon/2<1+3\epsilon/2$, so $\upsilon(y)<\upsilon(x)-k'+\epsilon/2<2\epsilon=1/4$.
In the same way, $\upsilon(x)-k'>\upsilon(y)-\epsilon/2>-3\epsilon/2$, so $\upsilon(y')>\upsilon(x)-k-\epsilon/2>1-2\epsilon=3/4$.
Hence $\theta_0(y)=\pi(y)$ and $\theta_0(y')=\pi DD_0^{-1}(y')=\pi D(y)=\pi(y)$.
The definition does not involve $m$, so the maps for different $m$ agree on common points.

\ref{it:theta-invariant}
The map $B$ commutes with $D_0$ and preserves $\mathcal T_0$, so $K(Bx)=K(x)$, and $\theta_0B=\theta_0$ gives $\theta B=\theta$.
Let $x$ and $D_0x$ lie in $\mathcal T(I_m,\varrho_m)$ and let $k\in K(x)$.
Then $|k+1|\le m+2$ and $D_0^{-(k+1)}D_0x=D_0^{-k}x\in\mathcal T_0$, so $k+1\in K(D_0x)$ and $\theta(D_0x)=\theta_0(D_0^{-k}x)=\theta(x)$.

\ref{it:theta-diffeo}
Since $\mathcal T_0$ is open, an element of $K(x_0)$ lies in $K(x)$ for all $x$ near $x_0$.
Thus $\theta=\theta_0\circ D_0^{-k}$ near $x_0$ with a fixed $k$, and $\theta$ is smooth.
At a point with $z=0$, we have $\mathsf r=0$ and $d\mathsf r=0$, so $\Theta_0$ is the identity to first order there.
Hence $\theta(0,w)=\pi(0,w-kL)=\pi(0,w)$, and $d\theta$ is invertible at the points with $z=0$.
The closure of $\mathcal T(I_m,\varrho_m/2)\cap\{z=0\}$ is compact modulo $B$.
After decreasing $\varrho_m$, the differential $d\theta$ is therefore invertible on $\mathcal T(I_m,\varrho_m)$.

\ref{it:theta-structure}
Since $\pi$ is holomorphic, $\theta_0^*J_V=\Theta_0^*J_{\rm st}$.
Write $d\Theta_0=1+\mathsf e$ with $\mathsf e=\chi(\upsilon)\,d\mathsf r+\mathsf r\otimes d(\chi\circ\upsilon)$.
The Taylor expansion of the holomorphic map $\mathsf r$ gives $D^j_{\mathbb R}\mathsf r=O(\|z\|^{N+1-j})$, and $\chi\circ\upsilon$ has bounded derivatives.
Hence $D^j_{\mathbb R}\mathsf e=O(\|z\|^{N-j})$ for $0\le j\le2$.
The identity
\[
 \Theta_0^*J_{\rm st}-J_{\rm st}=(1+\mathsf e)^{-1}J_{\rm st}(1+\mathsf e)-J_{\rm st}=(1+\mathsf e)^{-1}(J_{\rm st}\mathsf e-\mathsf eJ_{\rm st})
\]
and the Leibniz rule give \eqref{eq:comparison} for $\theta_0$ on $\mathcal T_0$.
The bound is uniform because all terms are invariant under $B$ and $\mathcal T_0$ is relatively compact modulo $B$.
Near a point $x_0$, we have $\theta=\theta_0\circ D_0^{-k}$ with $|k|\le m+1$.
The map $D_0^{-k}$ is holomorphic, so $\theta^*J_V-J_{\rm st}$ is the pullback of $\theta_0^*J_V-J_{\rm st}$ by $D_0^{-k}$.
The derivatives of $D_0^{-k}$ are bounded on the tube, uniformly modulo $B$, and $\|z\circ D_0^{-k}\|\asymp\|z\|$ by \eqref{eq:model-height}.
The chain rule gives \eqref{eq:comparison} for $\theta$.

\ref{it:theta-lifts}
On $z=0$, the maps $B$ and $D_0$ are the translations of $w$ by $c$ and $L$.
By \cref{def:presentation}, $\pi(0,w)=\pi(0,w')$ exactly when $w'-w\in c\Z+L\Z$.
We take $\varrho_m$ so small that $D_0^k$ is defined on the tube for $|k|\le2m$.
Suppose that the assertion fails for every radius.
Then there are $x_n,x_n'\in\mathcal T(I_m,1/n)$ with $\theta(x_n)=\theta(x_n')$ that are not related by any $D_0^kB^q$ with $|k|\le2m$.
Applying powers of $B$, which changes neither hypothesis nor conclusion, we may assume that the imaginary parts of both $w$ coordinates lie in $[0,2\pi)$.
After passing to a subsequence, $x_n\to(0,w)$ and $x_n'\to(0,w')$ with $\upsilon(w),\upsilon(w')\in[-m,m]$.
By continuity of the map $\theta$ for $m+1$ and \ref{it:theta-diffeo}, $\pi(0,w)=\pi(0,w')$, so $w'=w+qc+kL$ for integers $q,k$.
Since $\Re c=0$, we get $k=\upsilon(w')-\upsilon(w)$ and $|k|\le2m$.
Put $y_n=D_0^kB^qx_n$.
Then $y_n\to(0,w')$.
For large $n$, the points $D_0^jB^qx_n$ with $j$ between $0$ and $k$ lie in $\mathcal T(I_{m+1},\varrho_{m+1})$, and \ref{it:theta-invariant} for $m+1$ gives $\theta(y_n)=\theta(x_n)=\theta(x_n')$.
By \ref{it:theta-diffeo} for $m+1$, $\theta$ is injective near $(0,w')$.
Hence $y_n=x_n'$ for large $n$, a contradiction.
Thus the assertion holds after decreasing $\varrho_m$.

\ref{it:theta-curve}
Since $E=\pi(\{0\}\times\C)$ and $\pi(0,w)=\pi(0,w+L)$, there is $w'$ with $\upsilon(w')\in[0,1)$ and $\pi(0,w')=\theta(x)$.
Then $\theta(0,w')=\theta(x)$, and \ref{it:theta-lifts} gives $x=D_0^kB^q(0,w')$.
Both maps preserve $z=0$.
\end{proof}
\section{The two periods in the new coordinates}\label{sec:periods}
We exchange the roles of the two periods and compute the resulting holomorphic change of coordinates.
Every $r\in\C$ has a unique expression $r=c\xi_1+\ell\xi_2$ with $\xi_1,\xi_2\in\R$, because $\Re c=0$ and $\Re\ell>0$.
Put $t=e^r$ and $E_r=\operatorname{diag}(e^{\alpha_jr})$.
Adding $c$ to $r$ adds one to $\xi_1$, so every $t\ne0$ has a logarithm with $0\le\xi_1\le1$.
Since $\Re(c\alpha_j)=-2\pi\Im\alpha_j$ and $\Re(\ell\alpha_j)=\beta_j\Re\ell$, we have
\begin{equation}\label{eq:moduli}
 |t|=e^{\xi_2\Re\ell},\qquad |e^{\alpha_jr}|=e^{-2\pi\xi_1\Im\alpha_j}|t|^{\beta_j},\qquad
 |r/c|\le|\xi_1|+\kappa_0\bigl|\log|t|\bigr| .
\end{equation}
The coordinate $\xi_1$ is a real linear function of $r$, so there is a constant $C_\xi$ with $|\xi_1(r)|\le C_\xi|r|$ for all $r\in\C$.
We use a transverse variable $s\in\C^2$.
Fix $R_1>0$, and for $\Xi\ge1$ and $0<t_0<1$ put
\[
 \mathcal G(\Xi,t_0)=\{(s,r)\in\C^2\times\C:\ \|s\|<R_1,\ |\xi_1|<\Xi,\ |e^r|<t_0\}.
\]
Put $\tau_0=-c/L$ and $K_0=2|\tau_0|+3$.
In this section, $C$ denotes a constant that depends only on $\Xi$ and may change from line to line.
On $\mathcal G(\Xi,t_0)$, define
\[
 \Psi(s,r)=\Phi^{r/c}(E_rs,0)=(z,w).
\]

\begin{lemma}\label{lem:chart}
For every $\Xi\ge1$, there are $t_0\in(0,1)$ and $C$ such that the following hold for all $(s,r)\in\mathcal G(\Xi,t_0)$.
\begin{enumerate}
\item\label{it:chart-domain} We have $e^{\eta(3|r/c|+K_0)}\|E_rs\|\le C|t|^{3\delta/2}<\varrho_0$.
Hence $\Psi$ is defined and holomorphic on $\mathcal G(\Xi,t_0)$, and
\begin{equation}\label{eq:coordinates-estimate}
 \|z\|\le C|t|^\delta,\qquad |w-Lr/c|\le C|t|^\delta,\qquad Lr/c=L\xi_1+c\xi_2 .
\end{equation}
\item\label{it:chart-deck} If $(s,r+c)$ also lies in $\mathcal G(\Xi,t_0)$, then $\Psi(s,r+c)=D_0\Psi(s,r)$.
\item\label{it:chart-determinant} On a branch of $r=\log t$,
\begin{equation}\label{eq:determinant}
 \det_{\C}\frac{\partial(z,w)}{\partial(s,t)}=
 \det_{\C}d\Phi^{r/c}_{(E_rs,0)}\,
 e^{(\alpha_1+\alpha_2)r}\frac{L+Q(E_rs)}{ct},
\end{equation}
with $|\det_{\C}d\Phi^{r/c}_{(E_rs,0)}-1|\le C|t|^\delta$.
The modulus of \eqref{eq:determinant} lies between $C^{-1}|t|^{\beta_1+\beta_2-1}$ and $C|t|^{\beta_1+\beta_2-1}$.
\item\label{it:chart-unique} If $(s_1,r_1)\in\mathcal G(\Xi,t_0)$ satisfies $\Psi(s_1,r_1)=\Psi(s,r)$ and $|r_1-r|\le1$, then $(s_1,r_1)=(s,r)$.
\item\label{it:chart-zero} We have $\Psi(0,r)=(0,Lr/c)$, and $z(\Psi(s,r))=0$ only for $s=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:chart-domain}
By \eqref{eq:moduli} and the choice of $\eta$, we have $e^{3\eta|r/c|}\le e^{3\eta\Xi}|t|^{-3\eta\kappa_0}=e^{3\eta\Xi}|t|^{-\delta/2}$.
Since $\beta_j\ge2\delta$ and $|t|<1$, \eqref{eq:moduli} also gives $\|E_rs\|\le C|t|^{2\delta}$.
The product is at most $C|t|^{3\delta/2}$, and we choose $t_0$ with $Ct_0^{3\delta/2}<\varrho_0$.
In particular, $(r/c,E_rs)\in\mathcal W$, so $\Psi$ is defined and holomorphic by \cref{lem:flow}.
The first estimate in \eqref{eq:flow-estimate} gives $\|z\|\le C|t|^{3\delta/2}$.
The second gives $|w-Lr/c|\le C(\Xi+\kappa_0|\log|t||)\,|t|^{3\delta/2}\le C|t|^\delta$, because $|t|^{\delta/2}\log|t|$ is bounded on $(0,1)$.
Finally, $L\ell=c^2$ gives $Lr/c=L\xi_1+c\xi_2$.

\ref{it:chart-deck}
Since $e^{c\alpha_j}=\lambda_j$, we have $E_{r+c}=\mathsf AE_r$.
By \ref{it:chart-domain}, the group law and the equivariance in \cref{lem:flow} apply at each step of
\[
 \Psi(s,r+c)=\Phi^1\Phi^{r/c}(\mathsf AE_rs,0)=\Phi^1\mathsf A\Phi^{r/c}(E_rs,0)=\mathsf A\Phi^1\Phi^{r/c}(E_rs,0)=D_0\Psi(s,r).
\]
In the second step, the equivariance is used at time $r/c$ for the points $E_rs$ and $\mathsf AE_rs=E_{r+c}s$.
In the third step, it is used at time one for $Z^{r/c}(E_rs)$ and its image under $\mathsf A$, which is $Z^{r/c}(E_{r+c}s)$.

\ref{it:chart-determinant}
Write $x_0=(E_rs,0)$ and $\mathsf X=(P,L+Q)$.
Differentiating the group law $\Phi^\tau\Phi^\sigma=\Phi^{\tau+\sigma}$ at $\sigma=0$ gives $\mathsf X(\Phi^\tau(x))=d\Phi^\tau_x\mathsf X(x)$.
Hence
\[
 \frac{\partial\Psi}{\partial s_j}=d\Phi^{r/c}_{x_0}(e^{\alpha_jr}e_j,0),\qquad
 \frac{\partial\Psi}{\partial r}=d\Phi^{r/c}_{x_0}\Bigl(\tfrac1c\mathsf X(x_0)+(\operatorname{diag}(\alpha_j)E_rs,0)\Bigr).
\]
The three vectors in parentheses form a matrix whose first two columns have last entry zero and whose third column has last entry $(L+Q(E_rs))/c$.
Its determinant is $e^{(\alpha_1+\alpha_2)r}(L+Q(E_rs))/c$.
Since $\partial/\partial t=t^{-1}\partial/\partial r$, this gives \eqref{eq:determinant}.
Because $\Phi^\tau(z,w)=(Z^\tau(z),w+U^\tau(z))$, the determinant of $d\Phi^\tau_{(z,w)}$ equals that of $d(Z^\tau)_z$.
The equation $\frac{\partial}{\partial\tau}d(Z^\tau)_z=dP_{Z^\tau(z)}\,d(Z^\tau)_z$ and Liouville's formula give
\[
 \det d(Z^\tau)_z=\exp\int_0^\tau\operatorname{tr}dP_{Z^{\tau'}(z)}\,d\tau' ,
\]
with the integral along the segment.
Since $\operatorname{tr}dP_0=0$, we have $|\operatorname{tr}dP_{z'}|\le C\|z'\|$ for $\|z'\|<\varrho_0$.
With $\tau=r/c$ and $z=E_rs$, the integral is at most $C|r/c|e^{\eta|r/c|}\|E_rs\|\le C|t|^\delta$, as in \ref{it:chart-domain}.
This gives the bound on $\det_{\C}d\Phi^{r/c}_{x_0}$.
By \eqref{eq:moduli}, $|e^{(\alpha_1+\alpha_2)r}|$ lies between two positive multiples of $|t|^{\beta_1+\beta_2}$.
Since $Q(0)=0$ and $\|E_rs\|\le C|t|^{2\delta}$, we have $|L+Q(E_rs)|\ge|L|/2$ after decreasing $t_0$.

\ref{it:chart-unique}
Put $\tau=(r_1-r)/c$.
By \ref{it:chart-domain}, the group law gives $\Phi^{-r/c}\Psi(s,r)=(E_rs,0)$ and $\Phi^{-r/c}\Psi(s_1,r_1)=\Phi^\tau(E_{r_1}s_1,0)$.
Hence $U^\tau(E_{r_1}s_1)=0$, and \eqref{eq:flow-estimate} gives
\[
 |L|\,|\tau|\le C_Q|\tau|e^{\eta|\tau|}\|E_{r_1}s_1\|\le C|\tau|\,|e^{r_1}|^{2\delta}.
\]
After decreasing $t_0$, the right-hand side is at most $|L|\,|\tau|/2$, so $\tau=0$ and $r_1=r$.
Then $E_rs=E_rs_1$, so $s_1=s$.

\ref{it:chart-zero}
The first assertion is \cref{lem:flow}\ref{it:flow-linear}.
If $z(\Psi(s,r))=0$, then $\Phi^{-r/c}\Psi(s,r)=(E_rs,0)$ gives $E_rs=Z^{-r/c}(0)=0$, so $s=0$.
\end{proof}

The map $B$ adds $c$ to $w$.
In the variables $(s,r)$, it becomes a change of coordinates that extends holomorphically across $t=0$.

\begin{lemma}\label{lem:shift}
There are constants $t_\gamma\in(0,1)$ and $C_\gamma$ with the following properties.
There are a holomorphic function $\tau$ and a holomorphic map $\gamma=(\gamma_s,\gamma_t)$ into $\C^2\times\C$, both defined for $\|s\|<R_1$ and $|t|<t_\gamma$.
\begin{enumerate}
\item\label{it:shift-time} We have $|\tau(s,t)-\tau_0|\le C_\gamma|t|$ and
\begin{equation}\label{eq:shift}
 \gamma(s,t)=(\gamma_s(s,t),te^{-c\tau(s,t)}).
\end{equation}
\item\label{it:shift-relation} Let $\Xi\ge1$, and let $t_0\le t_\gamma$ be sufficiently small, depending on $\Xi$, and at most the constant $t_0$ of \cref{lem:chart}.
Let $(s,r)\in\mathcal G(\Xi,t_0)$, and put $t=e^r$, $s'=\gamma_s(s,t)$ and $r'=r-c\tau(s,t)$.
Then $e^{r'}=\gamma_t(s,t)$ and $|r'-r-\ell|\le2\pi C_\gamma|t|$.
If $(s',r')\in\mathcal G(\Xi,t_0)$, then $\Psi(s',r')=B\Psi(s,r)$.
\item\label{it:shift-zero} There is a map $\Gamma\colon\C^2\to\C^2$ with $\gamma(s,0)=(\Gamma(s),0)$.
Moreover, $\gamma(0,t)=(0,\rho t)$ and $\frac{\partial\gamma_t}{\partial t}(s,0)=\rho$.
\item\label{it:shift-contraction} The map $\Gamma$ is a polynomial automorphism of $\C^2$ with polynomial inverse and $\Gamma(0)=0$.
Its differential at zero is $E_{-\ell}\exp(\tau_0\,dP_0)$, with eigenvalues $e^{-\ell\alpha_j}$ of modulus $e^{-\beta_j\Re\ell}<1$.
Its complex Jacobian determinant is the constant $e^{-\ell(\alpha_1+\alpha_2)}$.
The iterates of $\Gamma$ tend to zero uniformly on compact sets.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Taylor coefficients.}
Let $z_1,z_2$ be the coordinates in the Jordan basis.
Choose $\varrho_1>0$ such that the closed polydisk $|z_1|,|z_2|\le\varrho_1$ lies in the ball $\|z\|<\varrho_0e^{-\eta(|\tau_0|+1)}$.
For $|\tau-\tau_0|\le1$, the maps $Z^\tau$ and $U^\tau$ are holomorphic near this polydisk and bounded there by a constant $M$, by \cref{lem:flow}.
Write
\[
 Z_j^\tau(z)=\sum_Ia_{j,I}(\tau)z^I,\qquad U^\tau(z)=L\tau+\sum_{I\ne0}u_I(\tau)z^I .
\]
The coefficients are holomorphic in $\tau$, and Cauchy's estimates give $|a_{j,I}(\tau)|,|u_I(\tau)|\le M\varrho_1^{-|I|}$.
We have $a_{j,0}=0$ because $Z^\tau(0)=0$.
The equivariance in \cref{lem:flow} gives $a_{j,I}=0$ unless $\lambda^I=\lambda_j$, and $u_I=0$ unless $\lambda^I=1$.

\emph{Exponents.}
Write $\alpha\cdot I=i_1\alpha_1+i_2\alpha_2$ and $\beta\cdot I=i_1\beta_1+i_2\beta_2$.
If $\lambda^I=1$, then $e^{c(\alpha\cdot I)}=1$, so $n_I=\alpha\cdot I$ is an integer.
A real number $\alpha\cdot I$ equals $\Re(\ell(\alpha\cdot I))/\Re\ell=\beta\cdot I$.
Hence $n_I=\beta\cdot I\ge2\delta|I|>0$ for $I\ne0$, and so $n_I\ge1$.
If $\lambda^I=\lambda_j$, the same argument shows that $m_{j,I}=\alpha\cdot I-\alpha_j$ is an integer equal to $\beta\cdot I-\beta_j$.
Since $\beta_j<1$, we get $m_{j,I}>-1$, hence
\begin{equation}\label{eq:exponents}
 n_I\ge\max(1,2\delta|I|),\qquad m_{j,I}\ge\max(0,2\delta|I|-1).
\end{equation}

\emph{The series in $t$.}
Choose $R_1'$ such that $\|s\|<R_1$ implies $|s_1|,|s_2|<R_1'$, and choose $t_\gamma'\in(0,1)$ with $R_1'(t_\gamma')^{2\delta}\le\varrho_1/2$.
For $|\tau-\tau_0|<1$, $|s_i|<R_1'$ and $|t|<t_\gamma'$, put
\[
 \widehat U(\tau,s,t)=L\tau+\sum_{I\ne0}u_I(\tau)s^It^{n_I},\qquad
 \widehat Z_j(\tau,s,t)=\sum_Ia_{j,I}(\tau)s^It^{m_{j,I}} .
\]
By \eqref{eq:exponents}, the term with index $I$ is at most $M\varrho_1^{-|I|}R_1'^{|I|}(t_\gamma')^{2\delta|I|-1}\le M(t_\gamma')^{-1}2^{-|I|}$ in modulus.
There are $k+1$ indices with $|I|=k$, so both series converge normally and their sums are holomorphic.
Since $n_I\ge1$, the same bound with one factor $|t|$ kept gives
\begin{equation}\label{eq:time-series}
 |\widehat U(\tau,s,t)-L\tau|\le C_1|t|,\qquad C_1=M(t_\gamma')^{-1}\sum_I2^{-|I|} .
\end{equation}
Let $t=e^r$ with $(s,r)\in\mathcal G(\Xi,t_0)$.
After decreasing $t_0$, the point $E_rs$ lies in the polydisk of radius $\varrho_1$ by \eqref{eq:moduli}.
Since $(E_rs)^I=e^{(\alpha\cdot I)r}s^I$, the definitions give
\begin{equation}\label{eq:series-meaning}
 \widehat U(\tau,s,e^r)=U^\tau(E_rs),\qquad \widehat Z(\tau,s,e^r)=E_{-r}Z^\tau(E_rs).
\end{equation}

\ref{it:shift-time}
Choose $t_\gamma\le t_\gamma'$ with $C_1t_\gamma<|L|/2$, and let $|t|<t_\gamma$ from here on.
On the circle $|\tau-\tau_0|=1/2$, we have $|L\tau+c|=|L|/2>|\widehat U-L\tau|$ by \eqref{eq:time-series}, because $L\tau_0=-c$.
By Rouch\'e's theorem, the equation $\widehat U(\tau,s,t)=-c$ has exactly one solution $\tau=\tau(s,t)$ in the disk $|\tau-\tau_0|<1/2$.
The solution is holomorphic in $(s,t)$, since it is the integral of $\tau\,\partial_\tau\widehat U/(2\pi i(\widehat U+c))$ over the circle.
The equation reads $L(\tau-\tau_0)=-(\widehat U-L\tau)$, so $|\tau(s,t)-\tau_0|\le C_\gamma|t|$ with $C_\gamma=C_1/|L|$.
Define
\[
 \gamma_s(s,t)=E_{c\tau(s,t)}\widehat Z(\tau(s,t),s,t),\qquad \gamma_t(s,t)=te^{-c\tau(s,t)} .
\]

\ref{it:shift-relation}
Put $\tau=\tau(s,t)$ and $x_0=(E_rs,0)$.
We have $e^{r'}=e^re^{-c\tau}=\gamma_t(s,t)$, and $-c\tau_0=c^2/L=\ell$ gives $|r'-r-\ell|=|c|\,|\tau-\tau_0|\le2\pi C_\gamma|t|$.
By \eqref{eq:series-meaning}, $U^\tau(E_rs)=-c$ and $E_{r'}s'=E_{r-c\tau}E_{c\tau}E_{-r}Z^\tau(E_rs)=Z^\tau(E_rs)$.
Hence $\Phi^\tau(x_0)=(Z^\tau(E_rs),-c)$, that is, $(E_{r'}s',0)=B\Phi^\tau(x_0)$.
The flow commutes with $B$.
Since $|r/c-\tau|+|\tau|\le|r/c|+K_0$, \cref{lem:chart}\ref{it:chart-domain} allows the group law in
\[
 \Phi^{r'/c}(E_{r'}s',0)=\Phi^{r/c-\tau}B\Phi^\tau(x_0)=B\Phi^{r/c-\tau}\Phi^\tau(x_0)=B\Phi^{r/c}(x_0)=B\Psi(s,r).
\]
The left-hand side is $\Psi(s',r')$ when $(s',r')\in\mathcal G(\Xi,t_0)$.

\ref{it:shift-zero}
At $t=0$, \eqref{eq:time-series} gives $\widehat U=L\tau$, so $\tau(s,0)=\tau_0$.
Hence $\gamma_t(s,0)=0$ and $\frac{\partial\gamma_t}{\partial t}(s,0)=e^{-c\tau_0}=e^\ell=\rho$.
Put $\Gamma(s)=\gamma_s(s,0)$.
Only the terms with $m_{j,I}=0$ remain at $t=0$, and $E_{c\tau_0}=E_{-\ell}$, so
\begin{equation}\label{eq:contraction-formula}
 \Gamma_j(s)=e^{-\ell\alpha_j}\sum_{m_{j,I}=0}a_{j,I}(\tau_0)s^I .
\end{equation}
At $s=0$, all terms with $I\ne0$ vanish, so $\widehat U(\tau,0,t)=L\tau$, $\tau(0,t)=\tau_0$ and $\gamma(0,t)=(0,\rho t)$.

\ref{it:shift-contraction}
If $m_{j,I}=0$, then $\beta\cdot I=\beta_j$, so $|I|\le\beta_j/(2\delta)$.
Thus the sum in \eqref{eq:contraction-formula} is finite, and it defines a polynomial map on $\C^2$.
For $|I|=1$, a nonzero coefficient $a_{j,I}$ requires $\lambda_i=\lambda_j$ for the index $i$ of $I$.
Then $\alpha_i=\alpha_j$ and $m_{j,I}=0$.
Thus all linear terms of $Z^{\tau_0}$ remain, and $d\Gamma_0=E_{-\ell}\exp(\tau_0\,dP_0)$ by \cref{lem:flow}\ref{it:flow-linear}.
For $|I|\ge2$, the equation $\beta\cdot I=\beta_j$ implies that $I$ involves only indices $i$ with $\beta_i<\beta_j$.
Put $\mu_j=e^{-\ell\alpha_j}$, so $|\mu_j|=e^{-\beta_j\Re\ell}<1$.

If $\lambda_1\ne\lambda_2$, order the coordinates so that $\beta_1\le\beta_2$.
The matrix $dP_0$ commutes with $\mathsf A$, so it is diagonal, and it is nilpotent, so it vanishes.
If $\lambda_1=\lambda_2$, then $\beta_1=\beta_2$, so there are no terms with $|I|\ge2$, and $dP_0$ is strictly triangular in the Jordan basis.
Hence, after ordering the coordinates, we have in both cases
\[
 \Gamma(s_1,s_2)=(\mu_1s_1,\ \mu_2s_2+q(s_1))
\]
for a polynomial $q$ with $q(0)=0$.
Its inverse is $(s_1,s_2)\mapsto(\mu_1^{-1}s_1,\mu_2^{-1}(s_2-q(\mu_1^{-1}s_1)))$, and its Jacobian determinant is $\mu_1\mu_2=e^{-\ell(\alpha_1+\alpha_2)}$.
The first coordinate of $\Gamma^n(s)$ is $\mu_1^ns_1$, and $|q(\mu_1^ns_1)|\le C|\mu_1|^n$ on a compact set because $q(0)=0$.
The second coordinate $s_2^{(n)}$ satisfies $|s_2^{(n+1)}|\le|\mu_2|\,|s_2^{(n)}|+C|\mu_1|^n$, so it is at most a constant times $n\max(|\mu_1|,|\mu_2|)^{n-1}$.
Hence $\Gamma^n\to0$ uniformly on compact sets.
\end{proof}
\section{The quotient and its complex structure}\label{sec:extension}
We use the change \eqref{eq:shift} to fill the end by a Hopf surface and extend the complex structure across it.

\subsection{Coverage}\label{subsec:coverage}
The shell below represents a neighborhood of the end, and its coincidences are exactly the iterates of the change of coordinates.
Fix $\Xi=8$ and let $\theta$ be the map of \cref{lem:comparison} on $\mathcal T(I_{10},\varrho_{10})$.
Choose $t_0\le t_\gamma$ so small that \cref{lem:chart} holds on $\mathcal G(8,t_0)$, and that \cref{lem:shift}\ref{it:shift-relation} holds on $\mathcal G(8,t_0)$.
By \eqref{eq:coordinates-estimate}, $\Re(Lr/c)=\xi_1\Re L$, so $\upsilon(\Psi(s,r))=\xi_1+O(|t|^\delta)$ and $\|z(\Psi(s,r))\|=O(|t|^\delta)$.
After decreasing $t_0$, we get
\begin{equation}\label{eq:chart-in-tube}
 |\upsilon(\Psi(s,r))-\xi_1|<1,\qquad \Psi(\mathcal G(8,t_0))\subset\mathcal T(I_{10},\varrho_{10}).
\end{equation}
For $\|s\|<R_1$ and $0<|t|<t_0$, define
\[
 \hat p(s,t)=\theta(\Psi(s,r)),\qquad e^r=t,\quad|\xi_1|<8 .
\]

\begin{lemma}\label{lem:ball-map}
The map $\hat p$ is well defined and is a local diffeomorphism into $V$.
It satisfies $\hat p(0,e^r)=\pi(0,Lr/c)\in E$ and $\hat p(s,t)\notin E$ for $s\ne0$.
If $\|s\|<R_1$, $0<|t|<t_0$, $\|\gamma_s(s,t)\|<R_1$ and $|\gamma_t(s,t)|<t_0$, then $\hat p(\gamma(s,t))=\hat p(s,t)$.
\end{lemma}

\begin{proof}
Two logarithms of $t$ with $|\xi_1|<8$ differ by $nc$ for an integer $n$, and the logarithms $r+jc$ between them also have $|\xi_1|<8$.
By \cref{lem:chart}\ref{it:chart-deck}, $\Psi(s,r+nc)=D_0^n\Psi(s,r)$, and by \eqref{eq:chart-in-tube} the points $D_0^j\Psi(s,r)$ lie in the domain of $\theta$.
Hence \cref{lem:comparison}\ref{it:theta-invariant} gives the same value of $\theta$.
By \cref{lem:chart}\ref{it:chart-determinant}, $\Psi$ is locally biholomorphic in $(s,t)$, and $\theta$ is a local diffeomorphism.
The values at $s=0$ follow from \cref{lem:chart}\ref{it:chart-zero} and \cref{lem:comparison}\ref{it:theta-diffeo}.
For $s\ne0$, \cref{lem:chart}\ref{it:chart-zero} gives $z(\Psi(s,r))\ne0$, and \cref{lem:comparison}\ref{it:theta-curve} gives $\hat p(s,t)\notin E$.
For the last assertion, choose $r$ with $0\le\xi_1\le1$ and let $s',r'$ be as in \cref{lem:shift}\ref{it:shift-relation}.
We may decrease $t_0$ so that $2\pi C_\xi C_\gamma t_0<1$.
Since $\ell$ has $\xi_1=0$, the bound $|r'-r-\ell|\le2\pi C_\gamma|t|$ then gives $|\xi_1(r')|<2$, so $(s',r')\in\mathcal G(8,t_0)$.
Then $\Psi(s',r')=B\Psi(s,r)$, and $\theta B=\theta$ gives the claim.
\end{proof}

By \cref{lem:shift}\ref{it:shift-contraction}, there is a norm $\|\cdot\|_\Gamma$ on $\C^2$ whose operator norm satisfies $\|d\Gamma_0\|_\Gamma<1$.
In this section, the size of $s$ is measured by $\|s\|_\Gamma$.

\begin{lemma}\label{lem:shell-constants}
There are constants $R>0$, $t_2\in(0,t_0]$, $r_\gamma>0$, $t_3>0$ and $0<l_-\le l_+<1<l_t$ with the following properties.
Put $\mathcal D=\{\|s\|_\Gamma<R\}\times\{|t|<t_2\}$.
The ball $\|s\|_\Gamma<R$ lies in the ball $\|s\|<R_1$.
\begin{enumerate}
\item\label{it:shell-bounds} The map $\gamma$ is injective on $\mathcal D$, and for $(s',t')=\gamma(s,t)$ with $(s,t)\in\mathcal D$,
\[
 l_-\|s\|_\Gamma\le\|s'\|_\Gamma\le l_+\|s\|_\Gamma,\qquad |t'|\ge l_t|t| .
\]
\item\label{it:shell-inverse} Every $(s',t')$ with $\|s'\|_\Gamma<r_\gamma$ and $|t'|<t_3$ equals $\gamma(s,t)$ for exactly one $(s,t)\in\mathcal D$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{lem:shift}\ref{it:shift-zero}, the differential of $\gamma$ at $(0,0)$ is block diagonal with blocks $d\Gamma_0$ and $\rho$, hence invertible.
By the inverse function theorem, $\gamma$ maps an open neighborhood $\mathcal O_1$ of $(0,0)$ biholomorphically onto an open set.
Since $\gamma_s(0,t)=0$, we have $\gamma_s(s,t)=\mathsf M(s,t)s$ with $\mathsf M(s,t)=\int_0^1\partial_s\gamma_s(\sigma s,t)\,d\sigma$.
The matrix $\mathsf M$ is continuous with $\mathsf M(0,0)=d\Gamma_0$.
Put $l_+=(1+\|d\Gamma_0\|_\Gamma)/2$ and $l_-=1/(2\|d\Gamma_0^{-1}\|_\Gamma)$.
Near $(0,0)$, we have $\|\mathsf M\|_\Gamma\le l_+$ and $\|\mathsf M^{-1}\|_\Gamma\le1/l_-$, which gives the bounds on $\|s'\|_\Gamma$.
By \cref{lem:shift}\ref{it:shift-time}, $|t'|=|t|\,|e^{-c\tau(s,t)}|\ge|t|\,|\rho|e^{-2\pi C_\gamma|t|}$.
Put $l_t=(1+|\rho|)/2$.
Choose $R$ and $t_2$ so small that $\mathcal D\subset\mathcal O_1$, that the three bounds hold on $\mathcal D$, and that the ball $\|s\|_\Gamma<R$ lies in $\|s\|<R_1$.
Then $\gamma(\mathcal D)$ is an open neighborhood of $(0,0)$, and we choose $r_\gamma$ and $t_3$ so that it contains the set in \ref{it:shell-inverse}.
\end{proof}

For $a\in\mathcal D$ and an integer $q\ge0$, we write $\gamma^q(a)$ for the $q$th iterate when $a,\gamma(a),\dots,\gamma^{q-1}(a)$ lie in $\mathcal D$.
Choose $r_0>0$ with $2r_0\le r_\gamma$ and $2r_0/l_-<R$.
For $0<\epsilon\le\min(t_2,t_3)$, the \emph{shell} is
\[
 \mathcal A=\{(s,t):\ r_0<\|s\|_\Gamma<R,\ |t|<\epsilon\},
\]
and the \emph{punctured shell} is $\mathcal A\cap\{t\ne0\}$.
By \cref{lem:ball-map}, $\hat p$ restricts to a local diffeomorphism from the punctured shell into $V\setminus E$.

\begin{lemma}\label{lem:coincidence}
For all sufficiently small $\epsilon$, the following holds.
Let $a=(s,t)$ and $a_1=(s_1,t_1)$ be points of the punctured shell.
Then $\hat p(a)=\hat p(a_1)$ if and only if $a_1=\gamma^q(a)$ or $a=\gamma^q(a_1)$ for some $q\ge0$.
For arbitrary points $a$ and $\gamma^q(a)$ of $\mathcal A$, we have $l_+^qR>r_0$.
\end{lemma}

\begin{proof}
If $a$ and $\gamma^q(a)$ lie in $\mathcal A$, then \cref{lem:shell-constants}\ref{it:shell-bounds} gives $r_0<\|\gamma_s^q(a)\|_\Gamma\le l_+^q\|s\|_\Gamma<l_+^qR$.
If moreover $t\ne0$, then \cref{lem:ball-map} applied $q$ times gives $\hat p(\gamma^q(a))=\hat p(a)$.

Conversely, let $\hat p(a)=\hat p(a_1)$.
Choose logarithms $r,r_1$ of $t,t_1$ with $\xi_1\in[0,1]$.
By \eqref{eq:chart-in-tube}, $\Psi(s,r)$ and $\Psi(s_1,r_1)$ lie in $\mathcal T(I_2,\varrho_2)$ after decreasing $\epsilon$.
By \cref{lem:comparison}\ref{it:theta-lifts}, $\Psi(s_1,r_1)=D_0^kB^q\Psi(s,r)$ with $|k|\le4$.
Replace $r_1$ by $r_1-kc$.
By \cref{lem:chart}\ref{it:chart-deck}, this replaces $\Psi(s_1,r_1)$ by $D_0^{-k}\Psi(s_1,r_1)$, and now $\Psi(s_1,r_1)=B^q\Psi(s,r)$ with $\xi_1(r_1)\in[-4,5]$.
Interchanging the two points if $q<0$, we may assume $q\ge0$, with both values of $\xi_1$ in $[-4,5]$.
The $w$ coordinates of the two images differ by $qc$.
By \eqref{eq:coordinates-estimate} and $c^2/L=\ell$, there is a constant $C_2$ with
\begin{equation}\label{eq:iteration-distance}
 |r_1-r-q\ell|\le C_2(|t|^\delta+|t_1|^\delta)\le\tfrac12 ,
\end{equation}
where the second inequality holds after decreasing $\epsilon$.

We now apply $\gamma$ to $a$ repeatedly, without assuming that $q$ is bounded or that the iterates stay in $\mathcal A$.
Put $C_0=e^{3/2}|\rho|/(|\rho|-1)$, and let $C_\xi$ be the constant of \cref{sec:periods}.
Decrease $\epsilon$ so that $C_0\epsilon<t_2$ and $2\pi C_\gamma C_0\epsilon\le\min(1/2,1/C_\xi)$.
Put $(s^{(0)},r^{(0)})=(s,r)$ and, as long as $(s^{(j)},e^{r^{(j)}})\in\mathcal D$,
\[
 s^{(j+1)}=\gamma_s(s^{(j)},t^{(j)}),\qquad r^{(j+1)}=r^{(j)}-c\tau(s^{(j)},t^{(j)}),\qquad t^{(j)}=e^{r^{(j)}} .
\]
We claim that, for $0\le j\le q$, the point $(s^{(j)},t^{(j)})$ lies in $\mathcal D$ and
\begin{equation}\label{eq:iteration-claim}
\begin{gathered}
 \|s^{(j)}\|_\Gamma\le l_+^j\|s\|_\Gamma,\qquad \Psi(s^{(j)},r^{(j)})=B^j\Psi(s,r),\\
 |r^{(j)}-r-j\ell|\le2\pi C_\gamma\sum_{i<j}|t^{(i)}|\le2\pi C_\gamma C_0|t_1| .
\end{gathered}
\end{equation}
This holds for $j=0$.
Suppose it holds up to some $j<q$.
For $i\le j$, the bound on $r^{(i)}$ is at most $1/2$, so $|t^{(i)}|\le e^{1/2}|t|\,|\rho|^i$.
By \eqref{eq:iteration-distance}, $|t|\,|\rho|^q=|e^{r+q\ell}|\le e^{1/2}|t_1|$.
Summing the geometric series and using $j+1\le q$ gives
\[
 \sum_{i\le j}|t^{(i)}|\le e^{1/2}|t|\frac{|\rho|^{j+1}}{|\rho|-1}\le C_0|t_1|<C_0\epsilon<t_2 .
\]
\Cref{lem:shell-constants}\ref{it:shell-bounds} gives the bound on $\|s^{(j+1)}\|_\Gamma$.
By \cref{lem:shift}\ref{it:shift-time} and $-c\tau_0=\ell$, we have $|r^{(j+1)}-r^{(j)}-\ell|\le2\pi C_\gamma|t^{(j)}|$, which gives the bound on $r^{(j+1)}$.
Since $j\ell$ has $\xi_1=0$, the choice of $\epsilon$ gives $|\xi_1(r^{(i)})-\xi_1(r)|\le1$ for $i\le j+1$.
This bound also gives $|t^{(j+1)}|\le e^{1/2}|t|\,|\rho|^{j+1}\le e|t_1|<t_2$, and hence $(s^{(j+1)},t^{(j+1)})\in\mathcal D$.
Also $(s^{(j)},r^{(j)})$ and $(s^{(j+1)},r^{(j+1)})$ lie in $\mathcal G(8,t_0)$, and \cref{lem:shift}\ref{it:shift-relation} gives $\Psi(s^{(j+1)},r^{(j+1)})=B\Psi(s^{(j)},r^{(j)})$.
This proves the claim.

For $j=q$, \eqref{eq:iteration-claim} gives $\Psi(s^{(q)},r^{(q)})=\Psi(s_1,r_1)$.
By \eqref{eq:iteration-claim} and \eqref{eq:iteration-distance}, $|r^{(q)}-r_1|\le1$.
Hence $(s^{(q)},r^{(q)})=(s_1,r_1)$ by \cref{lem:chart}\ref{it:chart-unique}, that is, $a_1=\gamma^q(a)$.
\end{proof}

\begin{lemma}\label{lem:coverage}
Let $\epsilon$ be as in \cref{lem:coincidence} and let $0<\epsilon'<\epsilon$.
There is an open neighborhood $\mathcal N$ of $E$ in $V$ such that every point of $\mathcal N\setminus E$ equals $\hat p(s,t)$ for some $(s,t)$ with
\[
 2r_0\le\|s\|_\Gamma\le2r_0/l_-,\qquad 0<|t|<\epsilon' .
\]
\end{lemma}

\begin{proof}
Choose $\xi_*<0$ with $e^{\xi_*\Re\ell}<\epsilon'$, and let $\mathcal K$ be the set of $r$ with $\xi_1\in[0,1]$ and $\xi_2\in[\xi_*-1,\xi_*]$.
The numbers $Lr/c=L\xi_1+c\xi_2$ with $r\in\mathcal K$ fill a closed period parallelogram of the lattice $c\Z+L\Z$.
By \cref{lem:ball-map}, the points $\hat p(0,e^r)=\pi(0,Lr/c)$ with $r\in\mathcal K$ therefore cover $E$.
Choose $0<t_a<t_b<\epsilon'$ such that $t_a<|e^r|<t_b$ for all $r\in\mathcal K$.
Since $\hat p$ is a local diffeomorphism, the image $\mathcal N$ of $\{\|s\|_\Gamma<2r_0\}\times\{t_a<|t|<t_b\}$ is open, and it contains $E$.

Let $v\in\mathcal N\setminus E$, so $v=\hat p(s^{(0)},t^{(0)})$ with $0<\|s^{(0)}\|_\Gamma<2r_0$ and $|t^{(0)}|<t_b$.
As long as $\|s^{(j)}\|_\Gamma<2r_0$, \cref{lem:shell-constants}\ref{it:shell-inverse} gives a point $(s^{(j+1)},t^{(j+1)})\in\mathcal D$ with $\gamma(s^{(j+1)},t^{(j+1)})=(s^{(j)},t^{(j)})$.
By \cref{lem:shell-constants}\ref{it:shell-bounds},
\[
 \|s^{(j)}\|_\Gamma/l_+\le\|s^{(j+1)}\|_\Gamma\le\|s^{(j)}\|_\Gamma/l_-,\qquad 0<|t^{(j+1)}|\le|t^{(j)}|/l_t .
\]
The norms grow geometrically, so there is a first index $n$ with $\|s^{(n)}\|_\Gamma\ge2r_0$.
Then $\|s^{(n)}\|_\Gamma\le2r_0/l_-$ and $|t^{(n)}|<t_b<\epsilon'$.
By \cref{lem:ball-map}, $\hat p(s^{(j+1)},t^{(j+1)})=\hat p(s^{(j)},t^{(j)})$ for each $j$, so $v=\hat p(s^{(n)},t^{(n)})$.
\end{proof}

\subsection{The quotient}\label{subsec:quotient}
The shell identifications give a compact Hausdorff smooth manifold with the required meridian.
Fix $\epsilon$ as in \cref{lem:coincidence}.
Let $\mathcal Y$ be the disjoint union of $V\setminus E$ and $\mathcal A$.
Define a relation $\sim$ on $\mathcal Y$ as follows.
\begin{enumerate}
\item Two points of $V\setminus E$ are related only if they are equal.
\item A point $v\in V\setminus E$ and a point $a\in\mathcal A$ are related if $t(a)\ne0$ and $v=\hat p(a)$.
\item Two points $a,a'\in\mathcal A$ are related if $a'=\gamma^q(a)$ or $a=\gamma^q(a')$ for some $q\ge0$.
\end{enumerate}
By \cref{lem:coincidence}, two points of the punctured shell are related exactly when they have the same image under $\hat p$.
Two points $(s,0),(s',0)$ of $\mathcal A$ are related exactly when $s'=\Gamma^n(s)$ for some $n\in\Z$.
Indeed, $\gamma(s,0)=(\Gamma(s),0)$, and for $n\ge0$ the points $\Gamma^j(s)$ with $j\le n$ stay in the ball $\|s\|_\Gamma<R$ by \cref{lem:shell-constants}\ref{it:shell-bounds}.
A point with $t=0$ is never related to a point with $t\ne0$ or to a point of $V\setminus E$.
Hence $\sim$ is an equivalence relation.
Let $X=\mathcal Y/{\sim}$ with the quotient topology and quotient map $\Pi\colon\mathcal Y\to X$, and put $H=\Pi(\mathcal A\cap\{t=0\})$.

\begin{lemma}\label{lem:quotient}
The space $X$ is compact, connected, Hausdorff and second countable, and $\Pi$ is open.
There is a unique structure of a smooth manifold on $X$ for which the restrictions of $\Pi$ to $V\setminus E$ and to $\mathcal A$ are local diffeomorphisms.
The restriction of $\Pi$ to $V\setminus E$ is a diffeomorphism onto $X\setminus H$.
The set $H$ is a closed submanifold, and the map $(s,0)\mapsto s$ induces a diffeomorphism from $H$ onto $(\C^2\setminus\{0\})/\langle\Gamma\rangle$, which is a compact complex surface.
\end{lemma}

\begin{proof}
\emph{The map $\Pi$ is open.}
We show that the saturation of an open set $\mathcal U\subset\mathcal Y$ is open.
If $\mathcal U\subset V\setminus E$, the saturation is the union of $\mathcal U$ and $\hat p^{-1}(\mathcal U)\cap\mathcal A$, which is open because $\hat p$ is continuous.
Let $\mathcal U\subset\mathcal A$.
The part of the saturation in $V\setminus E$ is $\hat p(\mathcal U\cap\{t\ne0\})$, which is open because $\hat p$ is a local diffeomorphism.
By \cref{lem:coincidence}, only $q\le q_{\max}$ occur in the relation on $\mathcal A$, where $q_{\max}$ is the largest integer with $l_+^{q_{\max}}R>r_0$.
The iterate $\gamma^q$ is defined on an open subset of $\mathcal D$, and it is injective and holomorphic there, hence an open map.
The part of the saturation in $\mathcal A$ is the union over $q\le q_{\max}$ of $\gamma^q(\mathcal U)\cap\mathcal A$ and $(\gamma^q)^{-1}(\mathcal U)\cap\mathcal A$, which is open.

\emph{The relation is closed in $\mathcal Y\times\mathcal Y$.}
On $(V\setminus E)\times(V\setminus E)$, the relation is the diagonal, which is closed because $V$ is Hausdorff.
Let $(a_n,a_n')\to(a,a')$ in $\mathcal A\times\mathcal A$ with $a_n\sim a_n'$.
After passing to a subsequence and interchanging the factors, $a_n'=\gamma^q(a_n)$ for a fixed $q\le q_{\max}$.
We show by induction on $j\le q$ that $\gamma^j(a)$ is defined and equals $\lim_n\gamma^j(a_n)$.
If this holds for $j<q$, then the $s$ coordinate of $\gamma^j(a)$ has norm at most $l_+^j\|s(a)\|_\Gamma<R$.
Its $t$ coordinate has modulus $\lim_n|t(\gamma^j(a_n))|\le\lim_n|t(a_n')|=|t(a')|<\epsilon$, because the moduli increase along the iteration.
Thus $\gamma^j(a)\in\mathcal D$, and the continuity of $\gamma$ gives the statement for $j+1$.
For $j=q$, we get $\gamma^q(a)=a'$, so $a\sim a'$.
Let $(v_n,a_n)\to(v,a)$ in $(V\setminus E)\times\mathcal A$ with $v_n=\hat p(a_n)$ and $t(a_n)\ne0$.
If $t(a)\ne0$, then $v=\hat p(a)$ by continuity.
Let $t(a)=0$, so $t(a_n)\to0$.
Write $v_n=\theta(\Psi(s_n,r_n))$ with $\xi_1(r_n)\in[0,1]$.
By \eqref{eq:coordinates-estimate}, after applying powers of $B$, a subsequence of the points $\Psi(s_n,r_n)$ converges to a point $(0,w)$ in the domain of $\theta$.
Since $\theta B=\theta$, we get $v=\theta(0,w)\in E$, which contradicts $v\in V\setminus E$.
So this case does not occur.

\emph{Hausdorff and second countable.}
Since $\Pi$ is open and the relation is closed, $X$ is Hausdorff.
The images under $\Pi$ of a countable base of $\mathcal Y$ form a countable base of $X$, because $\Pi$ is open.

\emph{Charts.}
The restriction of $\Pi$ to $V\setminus E$ is injective, continuous and open, hence a homeomorphism onto an open subset of $X$.
Its image is the complement of $H$, because every point of the punctured shell is related to a point of $V\setminus E$.
In particular, $H$ is closed.
We show that every $a\in\mathcal A$ has an open neighborhood $\mathcal U_a\subset\mathcal A$ on which $\Pi$ is injective.
Choose $\nu<\|s(a)\|_\Gamma<\nu'$ with $l_+\nu'<\nu$, and let $\mathcal U_a$ be the part of $\mathcal A$ with $\nu<\|s\|_\Gamma<\nu'$.
If $a_2=\gamma^q(a_1)$ with $q\ge1$ and $a_1,a_2\in\mathcal U_a$, then $\|s(a_2)\|_\Gamma\le l_+\nu'<\nu$, a contradiction.
Thus $\mathcal U_a$ exists, and $\Pi$ maps it homeomorphically onto an open subset of $X$.
We take as charts the inverses of these maps, with the coordinates $(s,t)$, and the charts of $V\setminus E$.
The transition maps are restrictions of $\hat p$, of the iterates of $\gamma$, and of their local inverses, all of which are smooth.
This is the smooth structure of the statement, and it is unique because the charts are prescribed.
In the charts $\mathcal U_a$, the set $H$ is $t=0$, so it is a submanifold.

\emph{The surface $H$.}
Since $\Gamma^n\to0$ uniformly on compact sets, a compact set $\mathcal C\subset\C^2\setminus\{0\}$ is disjoint from $\Gamma^n(\mathcal C)$ for all large $n$.
A point with $\Gamma^n(s)=s$ and $n\ge1$ satisfies $s=\Gamma^{kn}(s)\to0$, so $s=0$.
Thus $\langle\Gamma\rangle$ acts freely and properly discontinuously on $\C^2\setminus\{0\}$, and the quotient is a complex surface.
Let $s\ne0$ and choose $n$ with $\|\Gamma^n(s)\|_\Gamma<2r_0$.
The backward iteration in the proof of \cref{lem:coverage}, applied with $t=0$, gives an index $j$ with $2r_0\le\|\Gamma^{n-j}(s)\|_\Gamma\le2r_0/l_-$.
Thus every orbit meets the compact set $2r_0\le\|s\|_\Gamma\le2r_0/l_-$, which lies in $r_0<\|s\|_\Gamma<R$.
Consequently the quotient is compact, and the map $(s,0)\mapsto s$ from $\mathcal A\cap\{t=0\}$ to the quotient is surjective.
Its fibers are the classes of $\sim$, so it induces a bijection from $H$.
This bijection is a diffeomorphism, because both $\Pi$ and the quotient map by $\langle\Gamma\rangle$ are local diffeomorphisms in the coordinate $s$.

\emph{Compact and connected.}
Let $\epsilon'=\epsilon/2$, let $\mathcal N$ be as in \cref{lem:coverage}, and let $\mathcal C_{\mathcal A}$ be the set of $(s,t)$ with $2r_0\le\|s\|_\Gamma\le2r_0/l_-$ and $|t|\le\epsilon'$.
This is a compact subset of $\mathcal A$.
By \cref{lem:coverage}, $\Pi(\mathcal C_{\mathcal A})$ contains $\Pi(\mathcal N\setminus E)$, and it contains $H$ by the previous step.
Hence $X$ is the union of the compact sets $\Pi(V\setminus\mathcal N)$ and $\Pi(\mathcal C_{\mathcal A})$.
The set $V\setminus E$ is connected, because $E$ is a closed submanifold of real codimension four in the connected manifold $V$.
Its image $X\setminus H$ is dense, because every point of $\mathcal A$ with $t=0$ is a limit of points with $t\ne0$.
Hence $X$ is connected.
\end{proof}

We write $p_X\colon X\setminus H\to V\setminus E$ for the inverse of the restriction of $\Pi$ to $V\setminus E$.
By the definition of $\sim$, we have $p_X\circ\Pi=\hat p$ on the punctured shell.

\ref{it:meridian}
Fix a point $(s_*,0)$ of $\mathcal A$ and a small $t_*\ne0$ with logarithm $r_*$.
In the chart of $X$ given by $\mathcal A$, consider the circle $\vartheta\mapsto(s_*,t_*e^{i\vartheta})$, $0\le\vartheta\le2\pi$, in the disk $s=s_*$.
This disk is transverse to $H$.
Since $H$ is connected, all small circles about $H$ in transverse $C^1$ disks are freely homotopic in $X\setminus H$ up to orientation.
So it suffices to prove the statement for this circle.
Its image under $p_X$ is the loop $\vartheta\mapsto\hat p(s_*,t_*e^{i\vartheta})$.
The loops $\vartheta\mapsto\hat p(\sigma s_*,t_*e^{i\vartheta})$ with $0\le\sigma\le1$ form a free homotopy in $V$, because $\hat p$ is continuous on the ball $\|s\|<R_1$.
By \cref{lem:ball-map}, the loop for $\sigma=0$ is $\vartheta\mapsto\pi(0,L(r_*+i\vartheta)/c)$.
Its $w$ coordinate runs along the segment from $Lr_*/c$ to $Lr_*/c+L$, so it is the $L$-cycle on $E$.

\subsection{Integrability and the divisor}\label{subsec:integrability}
The high-order agreement of the two presentations makes the pulled-back structure extend with two derivatives.
Let $J$ be the almost complex structure on $X\setminus H$ for which $p_X$ is holomorphic.
In the chart $\mathcal A$, it is $\hat p^*J_V$ for $t\ne0$.
We extend it to $t=0$ by $J=J_{\rm st}$.
The transition maps $\gamma^q$ between the charts $\mathcal U_a$ are holomorphic for $J_{\rm st}$, so this defines $J$ at the points of $H$ consistently.

\begin{lemma}\label{lem:structure-extends}
Every point $(s_0,0)$ of $\mathcal A$ has a neighborhood in $\mathcal A$ and a constant $C$ such that, for $t\ne0$ in this neighborhood,
\[
 \bigl|D^j_{\mathbb R}(J-J_{\rm st})\bigr|\le C|t|^6,\qquad 0\le j\le2 .
\]
Consequently, $J$ is an almost complex structure of class $C^2$ on $X$.
\end{lemma}

\begin{proof}
Fix a polydisk $\mathcal P_0$ about $s_0$ whose closure lies in $r_0<\|s\|_\Gamma<R$.
Fix $\kappa_1\in(0,1/2]$ with $-C_\xi\log(1-\kappa_1)\le1$, where $C_\xi$ is the constant of \cref{sec:periods}.
Let $t_*\ne0$ be small and let $\mathcal P$ be the product of $\mathcal P_0$ with the disk $|t-t_*|<\kappa_1|t_*|$.
Choose a logarithm $r_*$ of $t_*$ with $\xi_1(r_*)\in[0,1]$, and on this disk the branch $r=r_*+\log(t/t_*)$ with the principal logarithm.
Then $|r-r_*|\le-\log(1-\kappa_1)$, so $|\xi_1(r)|\le2$.
Write $\tilde\Psi(s,t)=\Psi(s,r)$ on this branch.
It is holomorphic on $\mathcal P$, and $\hat p=\theta\circ\tilde\Psi$.
Put $\mathsf j=\theta^*J_V-J_{\rm st}$.
Since $\tilde\Psi$ is holomorphic, $\tilde\Psi^*J_{\rm st}=J_{\rm st}$, and therefore
\begin{equation}\label{eq:structure-difference}
 J-J_{\rm st}=(d\tilde\Psi)^{-1}\bigl(\mathsf j\circ\tilde\Psi\bigr)\,d\tilde\Psi .
\end{equation}
All constants below are independent of $t_*$, and $|t|\asymp|t_*|$ on $\mathcal P$.
We estimate the three factors on concentric polydisks of half and quarter the radii, using Cauchy's estimates.

\emph{The factor $d\tilde\Psi$.}
By \eqref{eq:coordinates-estimate}, the map $\tilde\Psi-(0,Lr_*/c)$ is bounded on $\mathcal P$.
The radii of $\mathcal P$ are fixed in $s$ and proportional to $|t_*|$ in $t$.
Hence a derivative of order $i$ of $\tilde\Psi$ is $O(|t|^{-i})$, and $D^j_{\mathbb R}d\tilde\Psi=O(|t|^{-1-j})$ for $j\le2$.

\emph{The factor $(d\tilde\Psi)^{-1}$.}
The entries of the adjugate matrix are products of two entries of $d\tilde\Psi$, hence $O(|t|^{-2})$.
By \cref{lem:chart}\ref{it:chart-determinant} and $\beta_1+\beta_2<2$, the determinant has modulus at least $C^{-1}|t|^{\beta_1+\beta_2-1}\ge C^{-1}|t|$.
Hence $(d\tilde\Psi)^{-1}=O(|t|^{-3})$.
This matrix is holomorphic, so its derivatives of order $j$ are $O(|t|^{-3-j})$.

\emph{The factor $\mathsf j\circ\tilde\Psi$.}
By \eqref{eq:comparison} and \eqref{eq:coordinates-estimate}, $(D^i_{\mathbb R}\mathsf j)\circ\tilde\Psi=O(|t|^{\delta(N-i)})$ for $i\le2$.
By the chain rule, a derivative of order $j$ of $\mathsf j\circ\tilde\Psi$ is a sum of terms $(D^i_{\mathbb R}\mathsf j)\circ\tilde\Psi$ with $i\le j$, each multiplied by derivatives of $\tilde\Psi$ of total order $j$.
Hence it is $O(|t|^{\delta(N-2)-j})$ for $j\le2$.

\emph{The product.}
By the Leibniz rule, a derivative of order $j\le2$ of \eqref{eq:structure-difference} is a sum of products of derivatives of the three factors of orders $j_1+j_2+j_3=j$.
Each product is $O(|t|^{-3-j_1}|t|^{\delta(N-2)-j_2}|t|^{-1-j_3})=O(|t|^{\delta(N-2)-6})$.
Since $\delta(N-2)>12$, this is $O(|t|^6)$.

\emph{Regularity.}
Extend $J-J_{\rm st}$ by zero to $t=0$.
The bound for $j=0$ shows that the extension is differentiable at the points with $t=0$, with derivative zero.
The bound for $j=1$ shows that the first derivatives are continuous and again differentiable at $t=0$ with derivative zero, and the bound for $j=2$ shows that the second derivatives are continuous.
\end{proof}

The Nijenhuis tensor of $J$ is continuous and vanishes on the dense set $X\setminus H$, where $J$ is integrable.
Hence it vanishes on $X$.
The version of the Newlander--Nirenberg theorem due to Hill and Taylor \cite[Theorem~1.1 and Proposition~5.1]{HT} applies locally with exponents $(r,s,p)=(2/3,3/4,12)$ in their notation.
Here, $0<r<s<1$ and $r+s>1$, and $sp=9$ exceeds the real dimension $6$.
A structure of class $C^2$ on a ball belongs to their H\"older and Sobolev spaces on a smaller ball.
The theorem gives, near every point of $H$, a coordinate map $g$ into $\C^3$ of class at least $C^1$ with invertible differential and $dg\circ J=i\,dg$.
On $X\setminus H$, such a map $g$ is a $C^1$ solution of the Cauchy--Riemann equations of the complex manifold $V\setminus E$, hence holomorphic there.
On the intersection of the domains of two such maps $g_1,g_2$, the map $g_1\circ g_2^{-1}$ is of class $C^1$ with complex linear differential, hence holomorphic.
Thus these maps and the charts of $V\setminus E$ form a complex atlas on $X$, and $p_X$ is a biholomorphism.
The maps $g$ are $C^1$ diffeomorphisms from the charts $\mathcal U_a$ of \cref{lem:quotient}.
At the points of $H$, we have $J=J_{\rm st}$ in the coordinates $(s,t)$, and the tangent space of $t=0$ is invariant under $J_{\rm st}$.
Hence the restriction of $g$ to $t=0$ is a $C^1$ map of $s$ with complex linear, injective differential, that is, a holomorphic immersion.
Thus $H$ is a complex submanifold of $X$, and the diffeomorphism of \cref{lem:quotient} is a biholomorphism from $H$ onto $(\C^2\setminus\{0\})/\langle\Gamma\rangle$.

\ref{it:hopf}
The properties of $\Gamma$ are in \cref{lem:shift}\ref{it:shift-contraction}.
To determine the holomorphic normal bundle, let $g$ be a coordinate map as above on a chart $\mathcal U_a$.
From $dg\circ J=i\,dg$ we get $dg+i\,dg\circ J_{\rm st}=i\,dg\circ(J_{\rm st}-J)$.
Hence the derivatives of $g$ in the directions $\bar s_1,\bar s_2,\bar t$ are $O(|t|^6)$ by \cref{lem:structure-extends}, and they vanish at $t=0$.
Since $g$ is of class $C^1$ and $\partial_{\bar t}g(s,0)=0$, the quotients $(g(s,t)-g(s,0))/t$ tend to $\partial_tg(s,0)$ locally uniformly as $t\to0$.
For fixed $t\ne0$, the derivatives of these quotients in the directions $\bar s_j$ are $O(|t|^5)$, because $g(s,0)$ is holomorphic in $s$.
A locally uniform limit of functions whose $\bar s_j$ derivatives tend to zero uniformly is holomorphic, by the distributional Cauchy--Riemann equations.
Thus $s\mapsto\partial_tg(s,0)$ is holomorphic.
It is not tangent to $g(H)$ because $dg$ is invertible.
Hence the class of the coordinate vector field $\partial_t$ modulo the tangent bundle of $H$ is a holomorphic frame of the normal bundle over the chart.
Under the transition map $\gamma$, this class at $(s,0)$ is sent to $\rho$ times the class at $(\Gamma(s),0)$, because $\frac{\partial\gamma_t}{\partial t}(s,0)=\rho$ by \cref{lem:shift}\ref{it:shift-zero}.
This identifies the normal bundle with the quotient of $(\C^2\setminus\{0\})\times\C$ by $(s,v)\mapsto(\Gamma(s),\rho v)$.

\begin{proof}[Proof of \cref{thm:replacement}]
The construction proves \ref{it:hopf} and \ref{it:meridian} on the resulting compact complex threefold.

\ref{it:jacobian} We compare real volume Jacobians to estimate the complex Jacobian.
Let $a=0$ be a reduced local holomorphic equation of $H$.
In the coordinates $(s,t)$, the function $a$ is of class $C^1$, vanishes on $t=0$ and has nonzero differential there.
Its differential at $t=0$ is complex linear for $J_{\rm st}$, so $a(s,t)=\partial_ta(s,0)\,t+o(|t|)$ with $\partial_ta(s,0)\ne0$.
Hence $|a|\asymp|t|$ locally.
With the notation of the proof of \cref{lem:structure-extends}, $p_X\circ\Pi=\theta\circ\tilde\Psi$.
The real Jacobian of the holomorphic map $\tilde\Psi$ is the square of the modulus of \eqref{eq:determinant}, hence comparable to $|t|^{2(\beta_1+\beta_2-1)}$ by \cref{lem:chart}\ref{it:chart-determinant}.
The real Jacobian of $\theta$, for the Euclidean metric and a Hermitian metric on $V$, is bounded above and away from zero.
Indeed, $\theta$ is a local diffeomorphism that is invariant under $B$, and a slightly smaller tube is relatively compact modulo $B$.
The coordinate maps $g$ are $C^1$ diffeomorphisms from the coordinates $(s,t)$, so passing to them changes the Jacobian by factors bounded above and away from zero.
Thus the real Jacobian of $p_X$ for Hermitian metrics on $X$ and $V$ is comparable to $|a|^{2(\beta_1+\beta_2-1)}$.
The real Jacobian of a holomorphic map is the squared modulus of its complex Jacobian determinant in unitary frames.
Thus \eqref{eq:jacobian} follows.
\end{proof}
\section{A periodic point and a rational curve avoiding it}\label{sec:automorphism}

We choose a K3 automorphism with a nondegenerate periodic point and a rational curve away from it.
The construction uses McMullen's surface and follows the lattice method of Viaclovsky \cite[Proposition~7.3]{Vi26b}.

By McMullen \cite[Theorem~8.1, pp.~27--28 and Appendix~A, p.~38]{McM}, there is a projective K3 surface $S$ with an automorphism $F$ acting on a nonzero holomorphic two-form $\sigma$ by a primitive twelfth root $\zeta_0$.
The characteristic polynomial of $F^*$ on $H^2(S,\Z)$ is
\[
 \mathcal P(x)=x^{22}-x^{21}-x^{12}+x^{11}-x^{10}-x+1.
\]
We need an exponent $n$ in each of $\{1,13\}$ and $\{2,10\}$ such that $F^n$ has a nondegenerate fixed point and $1-(F^n)^*$ is an integral isomorphism on $H^2(S,\Z)$.

For the second property, $\mathcal P\equiv-x$ modulo $x^{10}-1$, which is a unit there, and multiplication gives
\[
 \mathcal P(x)(1+x+x^2+x^3+x^4-x^6-x^7-x^8-x^9-x^{10}-x^{11})
 \equiv1\pmod{x^{13}-1}.
\]
Thus $1-x^n$ is a unit modulo $\mathcal P$ over $\Z$ for $n=1,2,5,10,13$.
Cayley--Hamilton proves integral invertibility.
An invariant nonzero effective divisor would have zero class, contradicting its positive intersection with an ample divisor.
In particular, all fixed points of these powers are isolated.

For $g=F^n$, the graph has intersection number $2+\operatorname{tr}(g^*|H^2(S,\Z))$ with the diagonal.
This is the Lefschetz fixed-point theorem, since $H^1(S)=H^3(S)=0$ and the traces on $H^0$ and $H^4$ are one.

\begin{lemma}\label{lem:local-length}
Let $h=(h_1,h_2)$ be a holomorphic map from a neighborhood of $0$ in $\C^2$ to $\C^2$ with an isolated zero at $0$.
Let $\cO$ be the ring of germs of holomorphic functions at $0$ and put $\mu=\dim_{\C}\cO/(h_1,h_2)$.
Then $\mu$ is finite.
For every sufficiently small ball about $0$ and every regular value $\varsigma$ of $h$ sufficiently close to $0$, the ball contains exactly $\mu$ points of $h^{-1}(\varsigma)$.
Moreover, $\mu=1$ if and only if $dh_0$ is invertible.
\end{lemma}

\begin{proof}
We show that the local ring of the source is a free module of rank $\mu$ over the local ring of the target.

\emph{A finite map.}
Take a closed ball $\overline{\mathbb B}$ about $0$ in the source that contains no other zero of $h$.
Let $\delta_0>0$ be the minimum of $\|h\|$ on its boundary, let $\mathbb B'$ be the ball $\|\varsigma\|<\delta_0$ in the target, and put $\mathbb U=\mathbb B\cap h^{-1}(\mathbb B')$.
The preimage in $\mathbb U$ of a compact subset of $\mathbb B'$ is closed in $\overline{\mathbb B}$ and disjoint from its boundary, hence compact.
Thus $h\colon\mathbb U\to\mathbb B'$ is proper.
Its fibers are compact analytic subsets of a ball, hence finite.
By the direct image theorem \cite[Chapter~IX, Theorem~5.1]{De12}, the sheaf $\mathcal F=h_*\cO_{\mathbb U}$ is coherent on $\mathbb B'$.
Since $h$ is proper with finite fibers, the stalk of $\mathcal F$ at $\varsigma$ is the direct sum of the local rings of $\mathbb U$ at the points of $h^{-1}(\varsigma)$.
In particular, the stalk at $0$ is $\cO$, as a module over the local ring $\cO'$ of $\mathbb B'$ at $0$ through $h^*$.
Thus $\cO$ is a finitely generated $\cO'$-module.
Let $\mathfrak m'$ be the maximal ideal of $\cO'$, generated by the coordinates $\varsigma_1,\varsigma_2$.
Then $\cO/\mathfrak m'\cO=\cO/(h_1,h_2)$ is a finite-dimensional vector space, so $\mu$ is finite.

\emph{Freeness at zero.}
The rings $\cO'$ and $\cO$ are regular local rings of dimension two, and $\cO$ is a finite $\cO'$-module.
Since $\cO/(h_1,h_2)$ has finite length, $h_1,h_2$ is a system of parameters of the regular ring $\cO$, hence a regular sequence.
Thus $\cO$ has depth two as an $\cO'$-module.
By the Auslander--Buchsbaum formula, a finite module over a regular local ring whose depth is the dimension of the ring is free.
The rank of $\cO$ over $\cO'$ is $\dim_{\C}\cO/\mathfrak m'\cO=\mu$.

\emph{Counting.}
A coherent sheaf with a free stalk of rank $\mu$ at $0$ is free of rank $\mu$ near $0$.
For $\varsigma$ near $0$, the fiber $\mathcal F_\varsigma/\mathfrak m'_\varsigma\mathcal F_\varsigma$ therefore has dimension $\mu$.
By the description of the stalks, it is the direct sum over $x\in h^{-1}(\varsigma)\cap\mathbb U$ of the local rings at $x$ modulo $h_1-\varsigma_1$ and $h_2-\varsigma_2$.
If $\varsigma$ is a regular value, then $h-\varsigma$ is a local coordinate system at each such $x$, and each summand is $\C$.
Hence $h^{-1}(\varsigma)\cap\mathbb B$ has exactly $\mu$ points.

\emph{The case $\mu=1$.}
If $dh_0$ is invertible, then $h_1,h_2$ are local coordinates and $\mu=1$.
If $\mu=1$, then $h_1,h_2$ generate the maximal ideal of $\cO$, so their differentials at $0$ are independent.
\end{proof}

At a fixed point of $g$, choose local coordinates $z$ and put $h(z)=g(z)-z$.
The linear change of coordinates $(z,z')\mapsto(z,z'-z)$ maps the diagonal to $\C^2\times\{0\}$ and the graph of $g$ to the graph of $h$.
The local intersection number does not change when $\C^2\times\{0\}$ is moved to $\C^2\times\{\varsigma\}$ for a small regular value $\varsigma$ of $h$, which exists by Sard's theorem.
The moved intersection is transverse, and transverse intersections of complex submanifolds count positively.
By \cref{lem:local-length}, the local intersection number is therefore $\mu=\dim_{\C}\cO/(h_1,h_2)$, which we call the \emph{length} of the fixed point.
It is one exactly when $dh$ is invertible at the fixed point, that is, when the fixed point is nondegenerate.

Reciprocity gives $\det(I-xF^*)=\mathcal P(x)$ on $H^2(S)$.
The coefficient of $x^n$ in $-x\mathcal P'(x)/\mathcal P(x)$ is therefore the required trace.
The resulting totals are in \cref{tab:fixed-powers}.

\begin{table}[ht]
\centering
\caption{Fixed-point intersection totals for the powers of $F$.}\label{tab:fixed-powers}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Power $n$ & 1 & 2 & 5 & 10 & 13\\
\midrule
Sum of local lengths & 3 & 3 & 3 & 13 & 16\\
\bottomrule
\end{tabular}
\end{table}

Local length cannot decrease on iteration.
Let $g$ be a local map fixing zero and put $h=g-\mathrm{id}$.
For small $z$ and $v$, we have $h(z+v)-h(z)=\mathsf M(z,v)v$ with the holomorphic matrix $\mathsf M(z,v)=\int_0^1dh_{z+\sigma v}\,d\sigma$.
With $v=h(z)$, this gives $h\circ g=\mathcal C_1h$ for $\mathcal C_1(z)=1+\mathsf M(z,h(z))$, and $\mathcal C_1(0)=dg_0$.
By induction, $h\circ g^j=\mathcal C_jh$ with $\mathcal C_j=(\mathcal C_{j-1}\circ g)\,\mathcal C_1$ and $\mathcal C_j(0)=(dg_0)^j$.
Summing $g^n-\mathrm{id}=\sum_{j=0}^{n-1}h\circ g^j$ gives
\[
 g^n(z)-z=\mathcal B_n(z)(g(z)-z),\qquad \mathcal B_n(0)=\sum_{j=0}^{n-1}(dg_0)^j.
\]
Hence the components of $g^n-\mathrm{id}$ lie in the ideal generated by those of $g-\mathrm{id}$, and the length of the fixed point for $g^n$ is at least its length for $g$.
If $\mathcal B_n(0)$ is invertible, the two ideals are equal and so are the lengths.
Since the totals for powers $1,2,5$ agree, $F^2$ and $F^5$ have precisely the fixed points of $F$, with unchanged lengths.
If $F$ has a simple (nondegenerate) fixed point, it remains simple for $F^2$.
Otherwise, the unique fixed point has length three and eigenvalues $1,\zeta_0$ by degeneracy and the multiplier on $\sigma$.
For $n=10,13$, the matrix $\mathcal B_n(0)$ is invertible since $12\nmid n$, so the length remains three.
Every other fixed point of $F^n$ has exact period $n$ because all proper divisors of $n$ lie in $\{1,2,5\}$.
Hence the remaining length $n$ gives one orbit of $n$ simple points.

Choose $n\in\{1,13\}$ for $d=12$ or $n\in\{2,10\}$ for $d=6$ so that $F^n$ has a nondegenerate fixed point $p_0$.
Take $G=F^n$ or $F^{-n}$ so that the germ $f$ of $G^{-1}$ at $p_0$ admits the logarithms of \cref{lem:sign}.
Write $G^*\sigma=\zeta\sigma$.
The order of $\zeta$ is $d$.
For either choice of $G$, $1-G^*$ is an integral isomorphism.

We next construct a smooth rational curve $C$ disjoint from $p_0$.
Let $U$ be the unimodular hyperbolic plane and $U(13)$ its scaling by $13$.
We determine $\operatorname{NS}(S)$ from its rank and discriminant.
By \cite[Theorem~8.1]{McM}, the even lattice $N=\operatorname{NS}(S)$ has rank $18$ and discriminant of absolute value $13^2$, and its signature is $(1,17)$ by the Hodge index theorem.
Let $N^*\subset N\otimes\Q$ be the dual lattice.
The group $A_N=N^*/N$ has order $13^2$ and carries the nondegenerate symmetric form $b_N\colon A_N\times A_N\to\Q/\Z$ induced by the intersection form.

\emph{The action on $A_N$.}
Let $\Phi_{12}(x)=x^4-x^2+1$, the minimal polynomial of $\zeta_0$ over $\Q$.
The kernel of $\Phi_{12}(F^*)$ on $H^2(S,\Q)$ is a rational subspace whose complexification contains $\sigma$.
Every integral class orthogonal to it is orthogonal to $\sigma$, hence lies in $N$ by the Lefschetz theorem on $(1,1)$-classes.
The subspace therefore contains $N^\perp$, so $\Phi_{12}(F^*)=0$ on $N^\perp$.
Since $H^2(S,\Z)$ is unimodular and $N$ is primitive, the projections of $H^2(S,\Z)$ to $N^*$ and $(N^\perp)^*$ induce an isomorphism $A_N\simeq (N^\perp)^*/N^\perp$ that commutes with $F^*$.
Since $(N^\perp)^*\subset N^\perp\otimes\Q$, also $\Phi_{12}(F^*)=0$ on $(N^\perp)^*$.
Thus $\Phi_{12}(F^*)=0$ on $A_N$.

\emph{An even unimodular overlattice.}
If $A_N$ were cyclic, $F^*$ would act on it as multiplication by an integer $k$.
Invariance of $b_N$ on a generator would give $k^2\equiv1\pmod{13^2}$ and $\Phi_{12}(k)\equiv1\pmod{13^2}$, contradicting $\Phi_{12}(F^*)=0$.
Hence $A_N\simeq(\Z/13)^2$.
Modulo $13$, the polynomial $\Phi_{12}$ is the product of $x-k$ for $k=2,6,7,11$.
Thus $F^*$ has an eigenvector $\xi\ne0$ in $A_N$ with one of these eigenvalues $k$.
Since $b_N(\xi,\xi)=k^2b_N(\xi,\xi)$ and $k^2\not\equiv1\pmod{13}$, we get $b_N(\xi,\xi)=0$.
Let $y\in N^*$ represent $\xi$.
Then $y^2$ is an integer, and it is even because $13y\in N$ and $(13y)^2=13^2y^2$ is even.
The lattice $\mathcal L=N+\Z y$ is therefore even.
It contains $N$ with index $13$, so it is unimodular of signature $(1,17)$.
By the classification of indefinite even unimodular lattices \cite[p.~5]{McM}, we have $\mathcal L\simeq U\oplus E_8(-1)^{\oplus2}$.

\emph{The sublattice $N$.}
The quotient $\mathcal L/N$ is cyclic of order $13$.
By unimodularity, there is a vector $v\in\mathcal L\setminus13\mathcal L$ with
\[
 N=\{t\in\mathcal L:(t,v)\equiv0\pmod{13}\}.
\]
Then $v/13$ lies in $N^*$.
Since $13A_N=0$, we have $v\in N$, and therefore $(v,v)\equiv0\pmod{13}$.
To put $v$ in the $U$ summand of $\mathcal L$ modulo $13$, write the standard pair of $U$ as $p,q$ and its orthogonal complement as $W$.
For $u_0\in W$, use the integral isometry
\[
 p\mapsto p,\quad q\mapsto q+u_0-\tfrac12(u_0,u_0)p,\quad
 t\mapsto t-(u_0,t)p\quad(t\in W).
\]
If the $p$ and $q$ coefficients both vanish modulo $13$, choose $u_0$ with $(u_0,v)\not\equiv0\pmod{13}$ by nondegeneracy of $W$ modulo $13$.
The isometry then makes the $p$ coefficient nonzero modulo $13$.
Interchanging $p,q$ if necessary, we may now write $v=a_0p+b_0q+w$, with $w\in W$ and $13\nmid b_0$.
Apply the isometry with $u_0$ chosen so that $w+b_0u_0\equiv0\pmod{13}$.
By isotropy, the $p$ coefficient then vanishes modulo $13$.
The condition $(t,v)\equiv0\pmod{13}$ now says that the $p$ coefficient of $t$ is divisible by $13$.
Consequently
\[
 \operatorname{NS}(S)\simeq U(13)\oplus E_8(-1)^{\oplus2}.
\]

A \emph{root} is a class of square $-2$ in $\operatorname{NS}(S)$.
Let $\varkappa$ be the sum of the standard isotropic pair in $U(13)$, with the sign for which it lies in the component of the positive cone that contains the ample classes.
It has square $26$.
It can be made nef by changing the isomorphism of $\operatorname{NS}(S)$ with $U(13)\oplus E_8(-1)^{\oplus2}$ by reflections in roots.
To see this, fix an ample class.
A reflection $x\mapsto x+(x,\mathsf d)\mathsf d$ in a root $\mathsf d$ is an isometry of $\operatorname{NS}(S)$ that preserves this component of the positive cone.
The images of $\varkappa$ under products of reflections therefore have positive integral intersection with the ample class, and we replace $\varkappa$ by an image for which this intersection is minimal.
Suppose that an irreducible curve $C'$ satisfies $(\varkappa,C')<0$.
If $C'^2\ge0$, then $C'$ lies in the closure of the same component of the positive cone, and two classes in this closure have nonnegative product because the signature is $(1,17)$.
Hence $C'^2<0$, and the adjunction formula gives $C'^2=-2$.
The reflection in $C'$ replaces $\varkappa$ by $\varkappa+(\varkappa,C')C'$, which has smaller intersection with the ample class, a contradiction.
Thus $\varkappa$ is nef.
A root perpendicular to $\varkappa$ lies in one of the two negative summands, since the perpendicular direction in $U(13)$ has square $-26$ and the summands are even and negative definite.
Choose a root $\mathsf d$ in each summand.
The Riemann--Roch theorem gives $\chi(\cO_S(\mathsf d))=2+\mathsf d^2/2=1$, so $\mathsf d$ or $-\mathsf d$ is effective by Serre duality.
Since $\varkappa$ is nef and perpendicular to this effective class, it is perpendicular to each of its components.
By the Hodge index theorem, each component has negative square, so it is a smooth rational curve and a root by the adjunction formula.
Each component therefore lies in one summand, and at least one lies in the summand of $\mathsf d$, because $\mathsf d$ does.
Choose one such curve from each summand.
By orthogonality, the two curves are disjoint.
Choose one that avoids $p_0$ and denote it by $C$.
\section{The threefold before the replacement}\label{sec:gluing}

We construct the compact threefold $V$ from the K3 data and determine its canonical powers and meromorphic functions.
The gluing and the function-field argument follow \cite[Sections~2, 3 and 7]{Vi26b}, with the continuation across the annulus bundle made explicit.

The exponential sequence identifies $\operatorname{Pic}(S)$ with integral classes of type $(1,1)$.
Both $1-G^*$ and its inverse preserve these classes.
Hence we can solve $M\otimes(G^*M)^{-1}\cong\cO_S(C)$ in $\Pic(S)$.
Let $\phi\colon G^*M\to M$ be the resulting holomorphic homomorphism with divisor $C$.
Normalize it by $\phi(p_0)=1$.
For $u=e^{-T}$ and large $T$, consider
\[
 W_u=\{(p,x,y):x\in M_p,\ y\in M_{Gp}^{\vee},\ x\otimes y=u\phi(p)\}.
\]
It is smooth.
Near $C$, choose local frames and coordinates $(z_1,z_2)$ with $z_1=u\phi(p)$.
The equation becomes $xy=z_1$.
Choose a Hermitian metric on $M$ and $T$ large enough that $u\max\|\phi\|<1/4$.
Let $Q_u\subset W_u$ be the set where $|x|\le1$ and $|y|\le1$.
Its two boundary components are disjoint smooth circle bundles.
Glue the $|y|=1$ boundary to the $|x|=1$ boundary by
\begin{equation}\label{eq:global-gluing}
 (p,x,y)\longmapsto(Gp,x'=1/y,y'),\qquad x'\otimes y'=u\phi(Gp).
\end{equation}
The map in \eqref{eq:global-gluing} is a biholomorphism between the collars $1/2<|y|<2$ and $1/2<|x'|<2$ and interchanges their sides.
The resulting compact space $V$ has a complex atlas.
It is connected since the fibers of $Q_u\to S$ are connected annuli or pairs of disks meeting at a point.
\Cref{fig:gluing} shows these fibers and the gluing.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \draw[gray] (0,2.4)--(8,2.4);
 \draw[gray] (0,0)--(8,0);
 \node[left] at (0,2.4) {$|x|=1$};
 \node[left] at (0,0) {$|y|=1$};
 \fill[black!14] (1.1,0) rectangle (2.1,2.4);
 \draw[fill=black!14] (1.6,0) ellipse (.5 and .15);
 \draw[fill=black!4] (1.6,2.4) ellipse (.5 and .15);
 \draw (1.1,0)--(1.1,2.4) (2.1,0)--(2.1,2.4);
 \draw[fill=white] (3.8,0) ellipse (.5 and .15);
 \draw[fill=white] (3.8,2.4) ellipse (.5 and .15);
 \draw (3.3,0)--(3.3,2.4) (4.3,0)--(4.3,2.4);
 \draw[fill=white] (6.2,0) ellipse (.5 and .15);
 \draw[fill=white] (6.2,2.4) ellipse (.5 and .15);
 \draw (5.7,0)--(6.7,2.4) (6.7,0)--(5.7,2.4);
 \fill (6.2,1.2) circle (1.5pt);
 \draw[->] (8.15,0) to[out=0,in=0] node[midway,right] {glue by $p\mapsto Gp$} (8.15,2.4);
 \draw[thick] (0,-1)--(8,-1) node[right] {$S$};
 \fill (1.6,-1) circle (1.5pt) node[below=2pt] {$p_0$};
 \fill (3.8,-1) circle (1.5pt) node[below=2pt] {$p$};
 \fill (6.2,-1) circle (1.5pt) node[below=2pt] {$C$};
\end{tikzpicture}
\caption{The space $Q_u$ over $S$, shown schematically. The fiber over $p\notin C$ is an annulus. Over $C$ it consists of two disks meeting at a point. The gluing closes the shaded annulus over the fixed point $p_0$ to an elliptic curve.}\label{fig:gluing}
\end{figure}

The annulus over $p_0$ becomes an elliptic curve $E$ with periods $c=2\pi i$ and $L=-T+c$.
In a frame of unit norm at $p_0$, write $w=\log x$.
Choose local coordinates $z$ centered at $p_0$ and the branch of $\log\phi$ that vanishes there.
The inverse of \eqref{eq:global-gluing} acts near the annulus by
\[
 (z,w)\longmapsto(f(z),w+L+\log\phi(f(z))).
\]
The annulus and its collars cover a slightly enlarged period strip.
Fix a bounded interval of $\Re w/\Re L$.
After shrinking the transverse disk, we extend the projection to $V$ over this interval by finitely many iterates of the gluing map and its inverse.
Thus $E\subset V$ has the suspension presentation of \cref{def:presentation}.
Adding $c$ to $\log u$ leaves the gluing unchanged.
The choice of this lift determines which cycle is represented by the meridian in \cref{thm:replacement}, as shown in \cref{fig:meridian}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \draw[fill=black!4] (0,0) circle (1.13);
 \fill (0,0) circle (1.35pt) node[below=2pt] {$t=0$};
 \draw[very thick,->] (.76,0) arc[start angle=0,end angle=356,radius=.76];
 \node at (0,-1.5) {Meridian in $X\setminus H$};
 \draw[->] (1.38,0) -- (4.85,0) node[midway,above] {$p_X$} node[midway,below] {and homotopy};
 \begin{scope}[shift={(5.6,-1.02)}]
  \draw[fill=black!4] (0,0) rectangle (4.45,2.04);
  \draw[->] (.08,0)--(2.28,0);
  \draw[->] (.08,2.04)--(2.28,2.04);
  \draw[->] (0,.05)--(0,1.19);
  \draw[->] (4.45,.05)--(4.45,1.19);
  \draw[very thick,->] (4.45,0)--(0,2.04) node[midway,above right] {$L$};
  \draw[thick,dashed,->] (3.65,.03)--(3.65,2.01) node[midway,right] {$c$};
  \node[left] at (0,2.04) {$L$};
  \node[left] at (0,0) {$-T$};
  \node[right] at (4.45,0) {$0$};
  \node[right] at (4.45,2.04) {$c$};
  \node at (2.22,-.48) {The $w$-plane above $E\subset V$};
 \end{scope}
\end{tikzpicture}
\caption{The meridian in a transverse disk and its image up to homotopy in $V$, shown schematically. Opposite edges on the right are identified. The $L$-cycle crosses the gluing once.}\label{fig:meridian}
\end{figure}

On the part of $W_u$ with $x\ne0$, put $\omega=\sigma\wedge dx/x$, pulling $\sigma$ back from $S$.
It is independent of frame and equals $-\sigma\wedge dy/y$ where $xy\ne0$.
Near $C$, the identity $d(xy)\wedge dx/x=dy\wedge dx$ shows that it extends without zeros.
Gluing pulls $\omega$ back to $\zeta\omega$, so $K_V$ has unitary constant transitions and $\Omega=\omega^{\otimes d}$ descends.
For every integer $m$,
\begin{equation}\label{eq:global-powers}
 H^0(V,K_V^{\otimes m})=
 \begin{cases}\C\Omega^{m/d}&d\mid m,\\0&d\nmid m.\end{cases}
\end{equation}
Indeed, the absolute value of a local coefficient in the unitary frames attains a maximum.
The maximum principle and connectedness make the section parallel.
The character of $K_V$ on the $L$-cycle of $E$ has exact order $d$.

The vector field $x\partial_x-y\partial_y$ is tangent to $W_u$, because it annihilates $x\otimes y$.
It agrees across \eqref{eq:global-gluing}, because $x'=1/y$ gives $x'\partial_{x'}=-y\partial_y$.
Hence it defines a holomorphic vector field on $V$, whose flow $\mathsf f^\tau$ is defined for all $\tau\in\C$ because $V$ is compact.
Fix a point $v_0$ on the curve $x=y=0$ and the coordinates $(x,y,z_2)$ near it.
For $\tau$ in a bounded subset of $\C$, the flow is $(x,y,z_2)\mapsto(e^\tau x,e^{-\tau}y,z_2)$ on a sufficiently small neighborhood of $v_0$.
Thus $\mathsf f^c$ is the identity near $v_0$, hence on the connected manifold $V$.
Therefore $\chi\cdot v=\mathsf f^\tau(v)$ with $\chi=e^\tau$ defines a holomorphic action of $\C^*$ on $V$.
For every $\chi\in\C^*$, it is given by $(x,y,z_2)\mapsto(\chi x,\chi^{-1}y,z_2)$ on a neighborhood of $v_0$ that depends on $\chi$.
For $g\in\mathcal M(V)$ and $\chi\in\C^*$, write $g_\chi(v)=g(\chi\cdot v)$.
Then $g\mapsto g_\chi$ is an automorphism of the field $\mathcal M(V)$ over $\C$, and $(g_\chi)_{\chi'}=g_{\chi\chi'}$.

To prove $\mathcal M(V)=\C$, we show that $g_\chi$ is rational in the action parameter $\chi$.
In the Laurent series in $\chi$ over $\mathcal M(V)$, the gluing forces every nonzero coefficient to have weight zero and to be constant.

\begin{lemma}\label{lem:rational-action}
Let $g\in\mathcal M(V)$.
Write $\mathbb K=\mathcal M(V)$.
There are $\mathsf P_1,\mathsf P_2\in\mathbb K[\chi,\chi^{-1}]$ with $\mathsf P_2\ne0$ and
\begin{equation}\label{eq:rational-action}
 g_\chi\mathsf P_2(\chi)=\mathsf P_1(\chi)\qquad(\chi\in\C^*).
\end{equation}
\end{lemma}

\begin{proof}
By Siegel's theorem as stated in \cite[p.~61]{Ca08}, $\mathcal M(V)$ is generated over $\C$ by finitely many elements.
For $k\ge0$, let $\mathcal F_k\subset\mathcal M(V)$ be the span of the monomials of degree at most $k$ in these generators.
Every element of $\mathcal M(V)$ is a quotient of two elements of some $\mathcal F_k$.
Let $\mathcal I_k$ be the set of $\chi\in\C^*$ for which $g_\chi$ is a quotient of two elements of $\mathcal F_k$.
The sets $\mathcal I_k$ increase with $k$ and cover the uncountable set $\C^*$, so some $\mathcal I_k$ is infinite.
Fix such a $k$ and a basis $b_1,\dots,b_K$ of $\mathcal F_k$.

Let $\cO_{v_0}$ be the ring of germs of holomorphic functions at $v_0$.
Write $b_j=B_j/B_0$ and $g=q_1/q_2$ with $B_j,B_0,q_1,q_2\in\cO_{v_0}$ and $B_0,q_2\ne0$.
For $\chi\in\C^*$, put $q_i^\chi(x,y,z_2)=q_i(\chi x,\chi^{-1}y,z_2)$.
By the local form of the action, the germ of $g_\chi$ at $v_0$ is $q_1^\chi/q_2^\chi$.
Let $\chi\in\mathcal I_k$, so $g_\chi\sum_j\mathsf m_jb_j=\sum_j\mathsf n_jb_j$ with complex numbers $\mathsf m_j,\mathsf n_j$, not all zero.
Multiplying by $B_0q_2^\chi$ gives
\[
 \sum_j\mathsf m_jB_jq_1^\chi-\sum_j\mathsf n_jB_jq_2^\chi=0\quad\text{in }\cO_{v_0}.
\]
Thus the $2K$ germs $B_jq_1^\chi$ and $B_jq_2^\chi$ are linearly dependent over $\C$.

If $q_i=\sum q_{i,abe}x^ay^bz_2^e$, then $q_i^\chi=\sum q_{i,abe}\chi^{a-b}x^ay^bz_2^e$.
Hence each Taylor coefficient of $B_jq_i^\chi$ is a finite sum of such terms, that is, a Laurent polynomial in $\chi$.
Form the matrix with $2K$ columns, indexed by the germs $B_jq_i^\chi$, and with one row for each monomial $x^ay^bz_2^e$, whose entries are these Laurent polynomials.
For $\chi\in\mathcal I_k$, its columns are dependent, so every minor of size $2K$ vanishes at $\chi$.
A Laurent polynomial with infinitely many zeros vanishes, so every minor of size $2K$ vanishes identically.
Hence the columns are linearly dependent over the field $\C(\chi)$.
Clearing denominators gives Laurent polynomials $\varphi_j,\psi_j$, not all zero, such that for every $\chi\in\C^*$
\[
 \sum_j\varphi_j(\chi)B_jq_1^\chi=\sum_j\psi_j(\chi)B_jq_2^\chi\quad\text{in }\cO_{v_0}.
\]
Put $\mathsf P_1=\sum_j\psi_jb_j$ and $\mathsf P_2=\sum_j\varphi_jb_j$.
Dividing by $B_0q_2^\chi$ gives \eqref{eq:rational-action} for the germs at $v_0$, and then on $V$ by the identity theorem.
If $\mathsf P_2=0$, then $\mathsf P_1=0$, and the independence of the $b_j$ over $\C$ shows that all $\varphi_j$ and $\psi_j$ vanish, a contradiction.
\end{proof}

Let $g\in\mathbb K$ and let $\mathsf P_1,\mathsf P_2$ be as in \cref{lem:rational-action}.
For $\chi'\in\C^*$ and $\mathsf P\in\mathbb K[\chi,\chi^{-1}]$, let $\mathsf P^{\chi'}$ be the result of applying $b\mapsto b_{\chi'}$ to the coefficients.
Applying this automorphism to the identity at $\chi$, and using the identity at $\chi\chi'$, we get for every $\chi\in\C^*$
\[
 g_{\chi\chi'}\mathsf P_2^{\chi'}(\chi)=\mathsf P_1^{\chi'}(\chi),\qquad
 g_{\chi\chi'}\mathsf P_2(\chi\chi')=\mathsf P_1(\chi\chi') .
\]
Hence $\mathsf P_1^{\chi'}(\chi)\mathsf P_2(\chi\chi')=\mathsf P_2^{\chi'}(\chi)\mathsf P_1(\chi\chi')$ for every $\chi\in\C^*$.
Both sides are Laurent polynomials in $\chi$ over the field $\mathbb K$ that agree at infinitely many elements of $\C\subset\mathbb K$, so they are equal in $\mathbb K[\chi,\chi^{-1}]$.
Thus the element $\mathsf q=\mathsf P_1/\mathsf P_2$ of $\mathbb K(\chi)$ satisfies $\mathsf q^{\chi'}(\chi)=\mathsf q(\chi\chi')$.
Expand $\mathsf q=\sum_{m\ge m_0}g_m\chi^m$ in the field $\mathbb K((\chi))$ of Laurent series.
Applying $b\mapsto b_{\chi'}$ to the coefficients and substituting $\chi\chi'$ for $\chi$ are automorphisms of this field, so the identity for $\mathsf q$ holds coefficient by coefficient:
\[
 (g_m)_{\chi'}=(\chi')^mg_m\qquad(\chi'\in\C^*).
\]
Each nonzero coefficient $g_m$ is thus an eigenfunction of integer weight $m$.

Let $\iota\colon W_u\cap\{|x|<2,\ |y|<2\}\to V$ be the natural map.
It is a local biholomorphism, and \eqref{eq:global-gluing} gives $\iota(p,x,y)=\iota(Gp,1/y,y')$ for $1/2<|y|<2$.
Let $g_m\ne0$ and put $\tilde g_m=g_m\circ\iota$.
On the $x$ collar $1/2<|x|<2$, over a chart of $S$ with a frame of $M$, we use the coordinates $(p,x)$.
The action is $(p,x)\mapsto(p,\chi x)$ there for $\chi$ near one.
Hence $\tilde g_mx^{-m}$ is unchanged by $x\mapsto\chi x$ for $\chi$ near one.
No slice $x=x_0$ is a component of its polar set, since otherwise all nearby slices would be components.
Put $\nu(p)=\tilde g_m(p,x_0)x_0^{-m}$, a meromorphic function on the chart.
Then $\tilde g_m=\nu(p)x^m$ on the collar, because both sides agree where $\tilde g_m$ is holomorphic.
A change of frame multiplies $x$ by a nowhere vanishing function of $p$, so the functions $\nu$ form a meromorphic section of $M^{-m}$ over $S$.
The set where $xy\ne0$ is an annulus bundle over $S\setminus C$, hence connected, and $(p,x)$ are coordinates on it.
By the identity theorem, $\tilde g_m=\nu(p)x^m$ on this set.
On the $y$ collar, $x=u\phi(p)/y$, so $\tilde g_m=\nu(p)(u\phi(p))^my^{-m}$ there.
The same point of $V$ is $\iota(Gp,1/y,y')$, where $\tilde g_m=\nu(Gp)y^{-m}$.
Comparing the two expressions over $S\setminus C$, and extending over $C$ as an identity of meromorphic sections, gives
\[
 \nu(Gp)=\nu(p)(u\phi(p))^m,\qquad G^*\operatorname{div}(\nu)-\operatorname{div}(\nu)=mC.
\]
The pullback by $G$ permutes the irreducible curves, so $G^*\operatorname{div}(\nu)$ and $\operatorname{div}(\nu)$ have the same sum of coefficients.
Hence $m=0$.
Then $\nu$ is a meromorphic function on $S$ with $\nu\circ G=\nu$.
Its polar divisor is effective and invariant under $G^*$, so it is zero, as shown in \cref{sec:automorphism}.
Thus $\nu$ is holomorphic, hence constant, and $g_0$ is constant on the collar and therefore on $V$.

Consequently $\mathsf q=g_0\in\C$, that is, $\mathsf P_1=g_0\mathsf P_2$.
Choose $\chi\in\C^*$ with $\mathsf P_2(\chi)\ne0$.
Then $g_\chi=g_0$, and applying the automorphism for $\chi^{-1}$ gives $g=g_0$.
Thus $\mathcal M(V)=\C$.
\section{The complex structures on the six-sphere}\label{sec:sphere}

We compute the integral topology of the filling and then prove \cref{thm:sphere}.
The relative calculation follows Viaclovsky \cite[Section~6]{Vi26b}, with the gluing maps recorded on integral homology.

All homology groups in this section have integer coefficients.
Put $\Lambda=H_2(S)$ and let $T_M$ be the unit circle bundle of $M$, identified with the $x$ boundary of $Q_u$.
Let $T_p$ be its fiber over $p$ and let $B_C=\{x=0\}\subset Q_u$.
This is a disk bundle over $C$, with fiber coordinate $y$, meeting the boundary of $Q_u$ transversely.

\emph{Fundamental groups.}
On $Q_u\setminus B_C$, the point is determined by $(p,x)$ with $x\ne0$, and the conditions are $|x|\le1$ and $|y|\le1$ for the resulting $y$.
The maps $(p,x)\mapsto(p,x|x|^{-\sigma})$ for $0\le\sigma\le1$ do not decrease $|x|$, so they preserve these conditions and give a deformation retraction onto $T_M$.
The submanifold $B_C$ has real codimension two, so every loop in $Q_u$ is homotopic to a loop in $Q_u\setminus B_C$.
Hence $\pi_1(T_M)\to\pi_1(Q_u)$ is surjective.
Since $S$ is simply connected, the homotopy sequence of the circle bundle shows that a fiber circle generates $\pi_1(T_M)$.
The fiber circle over a point $p\in C$ bounds the disk $\{y=0,\ |x|\le1\}$ over $p$ in $Q_u$.
Thus $Q_u$ is simply connected.
Let $\widetilde V$ be the union of copies $Q_u\times\{n\}$, $n\in\Z$, with the $y$ boundary of the $n$th copy glued to the $x$ boundary of the next copy by \eqref{eq:global-gluing}.
The shift $n\mapsto n+1$ generates a free and properly discontinuous action of $\Z$ on $\widetilde V$ with quotient $V$.
A finite chain of consecutive copies is simply connected, by induction on its length and van Kampen's theorem, because it is obtained from a shorter chain and a copy of $Q_u$ glued along the connected seam $T_M$.
Every loop in $\widetilde V$ lies in a finite chain, so $\widetilde V$ is the universal cover of $V$ and $\pi_1(V)=\Z$.
A loop in $V$ represents a generator if its lift joins a point of one copy to the corresponding point of an adjacent copy.
This holds for the $L$-cycle on $E$, along which $\Re w$ runs from $0$ to $-T$ and which crosses the seam once.

\emph{The circle bundle.}
Let $D(M)$ be the disk bundle and $\Delta_p$ its disk over $p$.
The relative Thom isomorphism for the pair $(S,\{p\})$ gives
\[
 H_j(D(M),T_M\cup\Delta_p)\simeq H_{j-2}(S,\{p\})=0\quad(j\le3),
\]
because $H_0(S,\{p\})=0$ and $H_1(S,\{p\})=H_1(S)=0$.
The sequence of the pair $(D(M),T_M\cup\Delta_p)$ therefore shows that $H_2(T_M\cup\Delta_p)\to H_2(D(M))$ is an isomorphism.
The projection identifies $H_2(D(M))$ with $\Lambda$.
By excision, $H_2(T_M,T_p)\simeq H_2(T_M\cup\Delta_p,\Delta_p)$, and the latter group is $H_2(T_M\cup\Delta_p)$ because $\Delta_p$ is contractible.
Hence the projection induces an isomorphism
\begin{equation}\label{eq:circle-bundle-homology}
 H_2(T_M,T_p)\xrightarrow{\ \sim\ }H_2(S,\{p\})=\Lambda .
\end{equation}
In the sequence $H_1(T_p)\to H_1(T_M)\to H_1(T_M,T_p)\to\widetilde H_0(T_p)=0$, the first map is surjective because the fiber circle generates $\pi_1(T_M)$.
Hence $H_1(T_M,T_p)=0$.

\emph{The piece $Q_u$.}
Since $T_M$ is a deformation retract of $Q_u\setminus B_C$, we have $H_j(Q_u,T_M)\simeq H_j(Q_u,Q_u\setminus B_C)$.
Excision to a tubular neighborhood of $B_C$ and the Thom isomorphism for its oriented normal bundle give
\[
 H_j(Q_u,T_M)\simeq H_j(Q_u,Q_u\setminus B_C)\simeq H_{j-2}(B_C)\simeq H_{j-2}(C).
\]
Under this isomorphism, a disk that meets $B_C$ once transversely represents a generator of $H_2(Q_u,T_M)\simeq H_0(C)=\Z$.
For $p\in C$, the disk $\Delta_p=\{y=0,\ |x|\le1\}$ over $p$ is such a disk, and we regard $T_M\cup\Delta_p$ as a subset of $Q_u$.
In the sequence of the triple $(Q_u,T_M\cup\Delta_p,T_M)$,
\[
 H_2(T_M\cup\Delta_p,T_M)\to H_2(Q_u,T_M)\to H_2(Q_u,T_M\cup\Delta_p)\to H_1(T_M\cup\Delta_p,T_M),
\]
the first group is $H_2(\Delta_p,T_p)=\Z$, generated by the disk, and the last group is $H_1(\Delta_p,T_p)=0$.
The first map sends a generator to a generator, so $H_2(Q_u,T_M\cup\Delta_p)=0$.
Hence $H_2(T_M\cup\Delta_p)\to H_2(Q_u)$ is surjective.
Its composite with the projection to $\Lambda$ is the isomorphism found above, so it is also injective, and the projection identifies $H_2(Q_u)$ with $\Lambda$.

Write $Q_0$ for the annulus over $p_0$.
We have $H_2(Q_0)=0$, $H_1(Q_0)=\Z$ and $H_1(Q_u)=0$, so the sequence of the pair $(Q_u,Q_0)$ is
\[
 0\to H_2(Q_u)\to H_2(Q_u,Q_0)\xrightarrow{\ \partial\ }H_1(Q_0)\to0 .
\]
The projection $H_2(Q_u,Q_0)\to H_2(S,\{p_0\})=\Lambda$ restricts to the isomorphism $H_2(Q_u)\simeq\Lambda$, so it splits the sequence.
Thus the projection and $\partial$ give an isomorphism
\begin{equation}\label{eq:piece-homology}
 H_2(Q_u,Q_0)\xrightarrow{\ \sim\ }\Lambda\oplus\Z .
\end{equation}

\emph{The gluing.}
Up to homeomorphism, $V$ is obtained from $Q_u$ and the cylinder $T_M\times[0,1]$ by attaching the two ends of the cylinder to the two boundary components of $Q_u$.
The end $T_M\times\{0\}$ is attached to the $x$ boundary by the identity $\iota_0$.
The end $T_M\times\{1\}$ is attached to the $y$ boundary by the inverse $\iota_1$ of \eqref{eq:global-gluing}, which sends the point $x'$ of $T_M$ over $Gp$ to the point with $y=1/x'$ over $p$.
Under this homeomorphism, $E$ is the union of $Q_0$ and $T_{p_0}\times[0,1]$.
Cover $V$ by a neighborhood of $Q_u$ that retracts onto $Q_u$ and by the open cylinder $T_M\times(0,1)$.
Their intersection retracts onto the two copies $T_M\times\{0\}$ and $T_M\times\{1\}$.
The relative Mayer--Vietoris sequence for this cover and the corresponding cover of $E$ contains
\[
 H_2(T_M,T_{p_0})^{\oplus2}\xrightarrow{\ \Sigma\ }H_2(Q_u,Q_0)\oplus H_2(T_M,T_{p_0})\to H_2(V,E)\to H_1(T_M,T_{p_0})^{\oplus2}=0,
\]
with $\Sigma(v_0,v_1)=(\iota_{0*}v_0+\iota_{1*}v_1,-v_0-v_1)$.
The map $(a,b)\mapsto a+\iota_{0*}b$ vanishes on the image of $\Sigma$ modulo the image of $\iota_{0*}-\iota_{1*}$.
It induces an isomorphism from the cokernel of $\Sigma$ onto the cokernel of
\[
 \iota_{0*}-\iota_{1*}\colon H_2(T_M,T_{p_0})\longrightarrow H_2(Q_u,Q_0),
\]
with inverse induced by $a\mapsto(a,0)$.
Thus $H_2(V,E)$ is this cokernel.
We compute the two maps under \eqref{eq:circle-bundle-homology} and \eqref{eq:piece-homology}.
The projection to $S$ composed with $\iota_0$ is the bundle projection, and composed with $\iota_1$ it is the bundle projection followed by $G^{-1}$.
Hence the components in $\Lambda$ are $v$ and $(G^{-1})_*v$.
The components in $H_1(Q_0)$ are the images of $\partial v\in H_1(T_{p_0})$ under the two inclusions of $T_{p_0}$ into the annulus $Q_0$.
In the unit frame at $p_0$, these inclusions are $x=x'$ and $x=ux'$ for $|x'|=1$, which are homotopic in $Q_0$.
Hence
\[
 (\iota_{0*}-\iota_{1*})v=((1-(G^{-1})_*)v,0).
\]
Poincar\'e duality identifies $(G^{-1})_*$ on $H_2(S)$ with $G^*$ on $H^2(S,\Z)$, so $1-(G^{-1})_*$ is an isomorphism of $\Lambda$ by \cref{sec:automorphism}.
Thus $H_2(V,E)\simeq\Z$.

Apply \cref{thm:replacement}, using the logarithms selected by \cref{lem:sign}, to obtain $(X,H)$ and $p_X\colon X\setminus H\to V\setminus E$.
Since $E$ has real codimension four in $V$, loops and homotopies of loops can be moved off $E$, so $\pi_1(V\setminus E)\to\pi_1(V)$ is an isomorphism.
Hence $\pi_1(X\setminus H)\simeq\Z$ through $p_X$.
Since $H$ has real codimension two, $\pi_1(X\setminus H)\to\pi_1(X)$ is surjective, and a meridian of $H$ bounds a transverse disk in $X$.
By \cref{thm:replacement}\ref{it:meridian}, the image of that meridian is freely homotopic in $V$ to the $L$-cycle up to orientation, hence a generator of the abelian group $\pi_1(V)$, as shown in \cref{fig:meridian}.
Thus the generator of $\pi_1(X\setminus H)$ becomes trivial in $\pi_1(X)$.
Therefore $X$ is simply connected.

Write $\widetilde H=\C^2\setminus\{0\}$ for the universal cover of the Hopf surface.
Each singular simplex of $H$ has a free orbit of lifts, so there is an exact sequence of chain complexes
\[
 0\longrightarrow C_*(\widetilde H)
 \xrightarrow{\Gamma_*-1} C_*(\widetilde H)
 \longrightarrow C_*(H)\longrightarrow0 .
\]
Since $\widetilde H$ retracts onto a three-sphere, $H_j(\widetilde H)$ is $\Z$ for $j=0,3$ and zero otherwise.
The map $\Gamma_*-1$ vanishes on $H_0(\widetilde H)$.
The homology sequence contains $H_2(\widetilde H)\to H_2(H)\to H_1(\widetilde H)$ and $H_1(\widetilde H)\to H_1(H)\to H_0(\widetilde H)\xrightarrow{0}H_0(\widetilde H)$.
Hence $H_2(H)=0$ and $H_1(H)=\Z$.
For a compact Hausdorff space and a closed subset, the quotient by the subset is the one-point compactification of the complement.
Hence $p_X$ induces a homeomorphism from $X/H$ onto $V/E$.
The pairs $(X,H)$ and $(V,E)$ are pairs of a compact manifold and a closed submanifold, so their relative homology is the reduced homology of the quotients.
This gives $H_j(X,H)\simeq H_j(V,E)$ for all $j$, and in particular $H_2(X,H)\simeq\Z$.
The boundary map from $H_2(X,H)$ to $H_1(H)=\Z$ is surjective because $X$ is simply connected.
Hence it is an isomorphism.
The pair sequence yields $H_2(X)=0$.

Both $E$ and $H$ have Euler number zero.
For $H$, this follows from Poincar\'e duality, $H_1(H)=\Z$ and $H_2(H)=0$.
The circle bundle $T_M$ also has Euler number zero.
The isomorphisms $H_j(X,H)\simeq H_j(V,E)$ give $e(X)-e(H)=e(V)-e(E)$, so $e(X)=e(V)$.
The Mayer--Vietoris sequence of the cover of $V$ used above gives $e(V)=e(Q_u)+e(T_M)-2e(T_M)=e(Q_u)$.
The isomorphisms $H_j(Q_u,T_M)\simeq H_{j-2}(C)$ give $e(Q_u)=e(T_M)+e(C)$.
Hence
\[
 e(X)=e(V)=e(Q_u)=e(C)=2.
\]
Since $H_1(X)=H_2(X)=0$, the universal coefficient theorem gives $H^1(X,\Z)=H^2(X,\Z)=0$ and $H^3(X,\Z)=\operatorname{Hom}(H_3(X),\Z)$.
Poincar\'e duality then gives $H_5(X)=H_4(X)=0$ and shows that $H_3(X)\simeq H^3(X,\Z)$ is free.
The Euler number is $2-\operatorname{rank}H_3(X)$, so $H_3(X)=0$ and $X$ is an integral homology sphere.
Its complex atlas makes it a smooth closed oriented six-manifold.
Since $H^2(X,\Z/2)=0$, it is spin.
It has the same vanishing groups $H^2,H^3$ and invariants as $S^6$ in Wall's classification \cite[hypothesis (H), p.~355, Theorems~3 and 5, pp.~358 and 361]{Wa66}.
Hence $X$ is diffeomorphic to the standard smooth $S^6$.

\begin{proof}[Proof of \cref{thm:sphere}]
We use $p_X$ and extension across $E$ to transfer meromorphic functions and sections of all canonical powers, including negative powers, from $X$ to $V$.
The estimate for $|\det_{\C}dp_X|$ in \eqref{eq:jacobian} gives the pole order of $p_X^*\Omega$ along $H$.

Since $E$ has codimension two in smooth $V$, Levi's continuation theorem \cite[Chapter~II, Theorem~8.11, p.~121]{De12} identifies $\mathcal M(X)$ via $p_X$ with a subfield of $\mathcal M(V)=\C$.
Thus $\mathcal M(X)=\C$.
For every integer $m$, Hartogs extension in local frames gives an injection
\[
 H^0(X,K_X^{\otimes m})\hookrightarrow H^0(V,K_V^{\otimes m}).
\]
By \eqref{eq:global-powers}, only multiples of $d$ can contribute.
The frame $\Omega$ has norm bounded above and away from zero on compact $V$.
The norm of the pullback of a section of $K_V^{\otimes d}$ is the norm of the section times $|\det_{\C}dp_X|^d$.
For a reduced local equation $a=0$ of $H$, \cref{thm:replacement} and $A=\beta_1+\beta_2$ therefore give
\[
 \|p_X^*\Omega\|\asymp |a|^{d(A-1)}=|a|^{-b},
 \qquad b=d(1-A).
\]
By \cref{lem:sign}, $0<b<d$ and $\gcd(b,d)=1$.
The norm of a positive power of $p_X^*\Omega$ is unbounded near $H$, so no nonzero multiple of it extends holomorphically.
The local section $(p_X^*\Omega)^{-1}/a^b$ has norm bounded above and away from zero and therefore extends holomorphically without zeros by removable singularities.
The inverse of $p_X^*\Omega$ extends with divisor $bH$.
By the injection and \eqref{eq:global-powers}, every nonzero section of a negative tensor power of $K_X$ is a scalar multiple of a power of this extension.

Fix $G$ and the logarithms and vary $T$ on a sufficiently large open ray.
A biholomorphism of two examples preserves $H$ as the support of the anticanonical generator's divisor.
Its restriction to the Hopf surfaces lifts to their universal covers $\C^2\setminus\{0\}$.
Applying Hartogs extension to the lift and its inverse gives an automorphism of $\C^2$ fixing zero.
It conjugates the two contracting generators up to inversion.
Inversion is impossible because all eigenvalues of both generators have modulus less than one.
Thus the modulus of the complex Jacobian determinant of the contracting generator at zero is intrinsic.
By \cref{thm:replacement}, it equals
\[
 \exp(-A\Re\ell)=\exp\left(-A\frac{4\pi^2T}{T^2+4\pi^2}\right).
\]
The derivative of $T/(T^2+4\pi^2)$ is $(4\pi^2-T^2)/(T^2+4\pi^2)^2$, which is negative for $T>2\pi$, and $A>0$.
Hence this modulus is strictly increasing for $T>2\pi$, giving uncountably many pairwise nonbiholomorphic examples for each $d$.
The graded rings distinguish the two degrees.
\end{proof}

\end{document}